\documentclass[12pt,oneside]{article}
\usepackage[a5paper,hmargin=20mm,top=20mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Murphy's law at Gorenstein points of socle degree five}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\AAf}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Ann}{\operatorname{Ann}}

\title{Murphy's law at Gorenstein points of socle degree five}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every singularity type of finite type over the integers occurs on a Hilbert scheme of points at a homogeneous local Gorenstein algebra of socle degree five. Length and embedding dimension vary. This answers Erman's Question 1.1. The same types occur on the exact-rank loci of the second catalecticants of quintics in divided powers. We recover the equations of a projective surface from a single rank condition, construct quintics with prescribed quadratic kernel and only translation tangents in negative degrees, and calculate the lower terms of their inverse systems over arbitrary local bases. Applications include Gorenstein components with prescribed generic nilpotence order, prescribed lifting heights over finite fields, cyclic commuting tuples and the schemes defined by the 111 equations for tensors.
\end{abstract}
\tableofcontents

\section{The singularity of the whole space}

A local Artin algebra can have a very rigid multiplication table and still have a very complicated deformation space. The distinction is particularly sharp when the table has a perfect trace. One functional then specifies the quotient by apolarity. The apparent simplicity of that description raises a question. How complicated can the ambient Hilbert scheme be at such a quotient, if we put an absolute bound on its socle degree?

We use Vakil's equivalence relation \cite{vakil,lee}. A pointed scheme is a scheme with a specified point, which may be nonclosed. A smooth map taking one point to another identifies their types. Take the equivalence relation generated by these identifications. A type is of finite type over $\ZZ$ if one representative is a scheme of finite type over $\ZZ$ with a point. We work over $\ZZ$ unless we indicate a different base.

\begin{theorem}\label{main}
Given such a type, there exist integers $N,b$ and a point of
\[
 \Hilb^\ell(\AAf^N),\qquad \ell=2(1+N+b),
\]
of that type. Its residue algebra of functions on the universal finite scheme is a standard graded local Gorenstein algebra, supported at zero, with Hilbert function
\[
                 (1,N,b,b,N,1).
\]
All its negative tangent vectors come from translations, which give $N$ independent vectors. One can arrange that $\binom{N+1}{2}-b$ is constant along an unbounded sequence of choices of $N$ for the given type.
\end{theorem}

For the relation with the completed-local-ring formulation, a smooth pointed map induces a formally smooth local map on completions in the adic sense. Indeed an infinitesimal lifting problem against Artin local test rings restricts to the local rings, where smoothness gives a lift. A local map to an Artin local ring kills a power of the maximal ideal and thus extends to the completion. Our equivalence uses the geometric smooth maps themselves, so also supplies these comparisons of formal deformation spaces. No identification of the two residue fields is stipulated.

The last assertion concerns the number of independent quadratic equations. This number can depend on the input singularity. Even though the fraction of missing quadrics in the Hilbert function tends to zero, those missing quadrics carry the equations for a full deformation space.

For the next statement let $T$ be the polynomial algebra on $N$ variables and let $F$ belong to the affine space of linear functionals on $T_5$. Define
\[
 C_F:T_2\longrightarrow T_3^*,\qquad
 C_F(q)(g)=F(qg).
\]
Use the ideal generated by the $(b+1)$-minors, and invert some $b$-minor. This defines the rank-$b$ locus, with its determinantal scheme structure. A homogeneous functional in this paper is a divided power form. The monomials in $T$ act by contraction, so there are no factorials in the matrix.

\begin{theorem}\label{cat}
Every type in Theorem~\ref{main} occurs on such a rank-$b$ locus with $N,b$ as there. One can use a functional whose apolar quotient is the point of Theorem~\ref{main}. The result also holds in the projective parameter space.
\end{theorem}

We prove these statements simultaneously. In particular the operation of passing from the homogeneous inverse system to the full Hilbert scheme will preserve the singularity type at our points. This is a local comparison. For a general apolar quotient there is no reason for this operation to preserve singularities.

\subsection{The question and the comparison with earlier results}

Erman \cite[Question 1.1]{erman} asked whether arbitrary singularities of finite type over the integers occur up to smooth equivalence on some Hilbert scheme of points of affine space. His Theorem 1.2 realizes them on punctual Hilbert function strata of homogeneous ideals. His starting point, as here, is Vakil's construction of surfaces. For a homogeneous ideal the degree-preserving deformations detect the singularity of the graded stratum. The other degrees can change even the number of irreducible components through the point.

Jelisiejew's work on elementary components \cite{elem} explains the importance of eliminating deformations which decrease degree. His subsequent theorem \cite[Theorem 1.3]{path} achieves Murphy's law up to retraction in affine dimension sixteen. A retraction records much more than a closed embedding. Still, if $B$ is a local ring, then
\[
       B\longrightarrow B[t]_{(\mathfrak m_B,t)}/(t^2)
          \longrightarrow B
\]
has composite the identity. When $B$ is a field the middle term already has a different singularity type. Conversely, adjoining $t$ with the relation $tx=0$ to $k[x]/(x^2)$ gives an example in which the generic point is reduced whereas the retracted scheme is generically nonreduced. These two tests explain why we need control in both directions. We allow the ambient dimension to grow to obtain smooth equivalence.

There is now a substantial literature distinguishing the local and generic phenomena. Jelisiejew \cite{four} constructed generically nonreduced components on fourfolds. Oszer \cite[Theorem 1.1]{oszer} proved nonreducedness inside the Gorenstein locus using connected sums and cubic inverse systems. He explains why the nonreduced structure detected by those examples occurs at embedded points. Our use of quintics produces components with a Gorenstein general point and arbitrary generic nilpotence order. In particular the two phenomena can occur together, with control over the order. The construction gives no comparably small dimension bound. We refer to \cite{open} for the distinctions among the many dimension and length questions and to \cite{irr} for another application of projective geometry to components of Hilbert schemes of points.

The contrast with short Gorenstein algebras is substantial. Over algebraically closed fields of characteristic different from two and three, Casnati, Jelisiejew and Notari \cite[Theorem A]{cjn} prove irreducibility of the Gorenstein locus through length thirteen. For length fourteen in six variables Jelisiejew \cite{vsp} connects smoothability for apolar algebras of cubic fourfolds with the Iliev--Ranestad divisor. A feature of that work relevant here is its use of relative apolarity. Sections~\ref{tables} and~\ref{lower} give the particular comparison needed in degree five directly on monomial charts.

Buczy\'nski and Keneshlou \cite[Theorem 1.2]{bk} identify exact-rank catalecticant schemes in a stable range with opens in projective bundles over Gorenstein loci. Their range includes degree $d\ge 2r$ for rank $r$ with both sides of the catalecticant of degree at least $r$. Here $d=5$ while $r=b$ is unbounded. Neither side has degree comparable with the rank. We construct the rank scheme first, and deduce the Hilbert scheme statement from its local geometry.

The tensor applications use the relationship between cyclic modules and commuting operators \cite{hj,js} and the algebra of a tensor with invertible slices \cite{jlp}. These applications concern equation schemes. A reduction of a scheme discards the very information used to detect nilpotence. In particular, they do not prove any singularity assertion for reduced secant varieties.

\subsection{Where the equations come from}

Suppose a projective surface has a quadratically generated ideal. Record the subspace $U$ of quadrics and the subspace $H$ of cubics generated by them. If the first relations are linear, imposing the correct rank of the multiplication of $U$ by linear forms recovers the Hilbert scheme near this embedded surface. This is a useful presentation because it involves only degrees two and three.

An attempt to encode this presentation by a single functional on quintics faces a mismatch. If $C_F$ has kernel $U$, its transpose usually has many more relations than $H$. Multiplying $U$ by linear forms and pairing against quadrics gives zero, but the many additional cubic relations leave room for the dimension of the product to jump in a deformation. There is a second issue. The quadratic subspace itself can move outside the space of old quadrics if we introduce extra variables.

Our solution lets both errors vary as independent unknowns. The first error has coefficients in a fixed complement of $H$. The second has terms linear and quadratic in the new variables. A test on each old linear syzygy and each new quadratic monomial gives a linear system in these errors. By designing a functional along lines in a finite affine geometry we make this system injective after removing shears of the coordinates. The linear system has coefficients on the deformed chart itself. Thus the same minor that detects an error over the residue field forces its exact vanishing in the local ring.

To handle negative tangents we need a different choice of test functional. The condition involved is a rank condition on the square of the apolar ideal. We give a sparse construction in the new variables, then restore the old ones by testing syzygies. The two choices of functional are witnesses for nonempty open subsets of one affine space. Their intersection suffices. No assertion that the sparse example passes the finite geometry test is needed.

Finally, after removing translations, the full deformation space has a filtered multiplication table. In degree four an inverse system for such a table must annihilate the square of its quadratic kernel. This constraint varies with the quintic. A relative calculation with four copies of the surface makes its solution space a vector bundle. This is the step which rules out additional equations in the degree-increasing directions.

\section{Local comparisons}\label{local}

We give several details of the comparisons that will be used repeatedly. In particular, statements about smoothness over singular schemes will be verified relative to the given base. A tangent calculation on a single fiber alone would not establish them.

\subsection{Pivots and images}

Let $B$ be a local ring and let $M$ be a rectangular matrix over $B$. If an $r$-minor is invertible, choose the corresponding rows and columns first and write
\[
          M=\begin{pmatrix}P&Q\\ R&S\end{pmatrix}.
\]
Elementary invertible operations change $M$ to a block identity of size $r$ and the complementary block $S-RP^{-1}Q$. The ideal of $(r+1)$-minors is precisely the ideal of the entries of this last block. Indeed each entry times $\det P$ is a minor, and the reverse containment follows after the block operations.

Two consequences will be useful. On the scheme where these minors vanish, the image and kernel are direct summands and are compatible with every base change. Also, if the kernel of a matrix with this pivot contains a specified direct summand of rank equal to the number of columns minus $r$, the minors vanish. For the latter assertion choose a complement to the specified summand. The map factors through that complement of rank $r$. In particular a Grassmannian variable for the kernel adds no scheme structure on a pivot open.

\begin{lemma}\label{middle}
Let $C_2\to C_1\to C_0$ be a complex of finite free modules over a local ring. If it is exact in the middle over the residue field, then it is exact in the middle and the image in $C_0$ is a direct summand. These conclusions persist after base change.
\end{lemma}
\begin{proof}
Choose elements of $C_2$ giving a basis of the first image on reduction. Extend their images to a basis of $C_1$ by lifting complementary vectors. The images of the complementary vectors in $C_0$ are independent on reduction. They extend to a basis there as well. In these bases the first list lies in the kernel by the complex identity and no nontrivial combination of the second list lies there. These are split assertions.
\end{proof}

\subsection{An explicit slice over a nonreduced base}

Let a smooth group with local coordinates $t_1,\dots,t_a$ at its identity act on a scheme $Y$. It suffices that the action and its inverse be defined near the point of interest. Let $y$ be a point and suppose functions $f_1,\dots,f_a$ vanish there. Write $S$ for their common zero scheme.

\begin{lemma}\label{slice}
If the derivative of $(f_i(g^{-1}y))_i$ at the identity in the group variables is invertible, then
\[
                 G\times S\longrightarrow Y,\quad
                    (g,s)\longmapsto gs
\]
is \'etale at $(1,y)$. Consequently $S$ and $Y$ have the same type there.
\end{lemma}
\begin{proof}
In $G\times Y$ impose $f_i(g^{-1}z)=0$. The change of variables $(g,z)\mapsto(g,g^{-1}z)$ identifies the incidence with $G\times S$ locally. Over $Y$ the imposed equations have an invertible relative Jacobian in the smooth parameter space at $(1,y)$. This gives an \'etale morphism by the relative Jacobian criterion. Projection to $S$ is smooth.
\end{proof}

For the additive groups below the change in a relation under an infinitesimal substitution is its ordinary directional derivative. This follows by expansion modulo the square of the substitution parameter in any characteristic. The sign depends on whether the action on functions uses the inverse substitution and has no effect on the pivot.

\subsection{Eliminating entries of negative weight}

Consider a scheme with coordinates $x_i$ of integral weights, defined by finitely many weight-homogeneous polynomials over a ring in weight zero. Localize if necessary near a point with all nonzero-weight entries zero. Write $x_-$ for the column of negative entries.

\begin{lemma}\label{neg}
If at this point the relative tangent space has no nonzero vector supported on the negative entries, then $x_-=0$ in the local ring.
\end{lemma}
\begin{proof}
Every monomial of an equation of negative weight contains a negative entry. Choose one such factor from each monomial to write these equations as $M(x)x_-$. At the point, the derivative of a nonnegative equation in a negative variable vanishes because the remaining coefficient has positive weight. Thus $M$ specializes to a matrix of full column rank. A left inverse over the local ring proves the assertion.
\end{proof}

The qualifier about weights matters. The equation $x=y^2$ has no first-order change in $x$ at the origin, yet $x$ does not vanish locally. In our use of the lemma the ideal generated by the negative entries contains every equation needed for elimination before taking derivatives. The point can lie over a prime of positive characteristic. We are not treating a multiple of that prime as zero in the local ring.

\subsection{Adjoining a general parameter}

If a vector bundle on a scheme has a nonempty open condition on the geometric fiber at $y$, defined over the residue field, one can choose the generic point of the affine fiber. Its field is purely transcendental over $\kappa(y)$. Projection of the total space is smooth there. Finitely many nonempty opens on the same affine fiber can be used at once since affine space is geometrically irreducible. This procedure avoids any assumption that the base field is infinite. Even a point at which the residue field is finite can be used as the starting point.

We use the standard facts on smoothness, flatness, projective cohomology and base change in the forms in \cite{stacks,hart}. All applications of openness near one point mean restriction to a Zariski neighborhood unless an \'etale map has been specified.

\section{Squares of quadratic equations}\label{square}

We begin with the only relative flatness statement about powers of ideals that is needed in this proof. There are two sources of difficulty. Even if the quadratic equations form a subbundle of a symmetric power, multiplication on its symmetric square need not have locally free cokernel. Also, an argument based on averaging four tensor factors could fail at the primes two and three.

For example, over $A=k[t]/(t^2)$ consider the quadrics $x^2,xy,y^2+tz^2$ in three variables. They span a direct summand. In their pairwise products the difference
\[
         x^2(y^2+tz^2)-(xy)^2=t x^2z^2
\]
gives a relation in the cokernel killed by the parameter. The class of $x^2z^2$ is nonzero on reduction. In a free $A$-module every element killed by $t$ is in $t$ times the module. Thus freeness of the cokernel can fail even on a base with just one geometric point. Smoothness of the projective family and the use of sufficiently high powers will enter essentially.

Let $A$ be a Noetherian local ring and $X$ a smooth projective $A$-scheme with a chosen closed embedding into a projective space over $A$. Let $L$ be the restriction of its hyperplane bundle. For $m$ large set
\[
 V_m=H^0(X,L^m),\qquad S_m=\operatorname{Sym}_A V_m,
\]
\[
 U_m=\ker\big(\operatorname{Sym}^2 V_m\to H^0(X,L^{2m})\big).
\]

\begin{theorem}\label{squarethm} For all sufficiently large $m$ the quotient
\[
                 \operatorname{Sym}^4 V_m/(U_m U_m)
\tag{3.1}
\]
is finite free over $A$ and its formation commutes with base change. In particular the products of the quadratic equations span a direct summand of constant rank. This treats the ordinary square of the homogeneous ideal in degree four of the embedding by the complete system $L^m$. The base can be nonreduced and of mixed characteristic.
\end{theorem}

The point of fixing the original embedding is to let $m$ vary while the auxiliary sheaves in the proof stay fixed. The main calculation is a splitting of an integral module of relations on four copies of a formal coordinate system.

\subsection{A finite map and a sheaf of coinvariants}

All products are over $A$. Regard points of the original projective space as lines of linear forms. Let
\[
                  q:X^4\longrightarrow P
\]
send a quadruple to the product of the four linear forms, in the projective space $P$ of quartics on the same variables. This morphism has $q^*\mathcal O_P(1)=L^{\boxtimes4}$. It is finite by properness and finite geometric fibers, since factorization over an algebraically closed field is unique up to scalars and permutation. Each nonempty geometric fiber is a single orbit on points.

On $X^4$ let $I_{ij}$ denote the ideal of the diagonal in factors $i,j$. Put
\[
 K=I_{12}I_{34}+I_{13}I_{24}+I_{14}I_{23},\qquad
 \mathcal C=\big(q_*(\mathcal O_{X^4}/K)\big)_{\mathfrak S_4}.
\]
The subscript means the module quotient by all differences $v-\sigma v$, with no averaging. This is coherent on $P$ since the action is over $P$.

\textbf{Claim.} $\mathcal C$ is flat over $A$.

Here and below flatness of a sheaf over $A$ refers to its stalks as modules over the appropriate localizations of $A$. The map $q$ need not be a quotient identifying the invariant structure sheaf. We only use its finiteness, the description of its geometric fibers on points and the pullback of the twisting bundle. In particular a possible failure of exactness of invariants in small characteristic does not enter through a quotient construction.

It suffices to check flatness at closed points of the closed fiber. Indeed the nonflat locus is closed by openness of flatness, and $P$ is proper over the local base. At such a point in the image we may make a faithfully flat local extension of the base to split the residue point and all the points above it, and complete. In detail, take a finite extension of the residue field containing the coordinates of these geometric points. Lift a tower of simple extensions by adjoining roots of monic lifts of their minimal polynomials, obtaining a finite free local extension, then complete it. This includes inseparable extensions. The sheaf construction commutes with flat base change by finiteness and the cokernel description. It suffices to check at a rational lift of the chosen point by faithful flatness of the induced local ring map.

Denote the resulting complete base by $B$. On completing the stalk at the rational point of $P$, the finite direct image splits into the product of the completed local modules over the points upstairs, by the decomposition of finite algebras over complete local rings \cite[Tag 0325]{stacks}. Completion commutes with the cokernel and detects flatness over the base by faithful flatness. Since the factors form one orbit, coinvariants of this product are the coinvariants of one factor by its stabilizer. Indeed transport each summand to the chosen one and add, modulo the stabilizer differences.

If no point occurs at least three times, a matching has both pairs separated, so $K$ is the unit ideal locally. In multiplicity pattern $3+1$, $K$ is the ideal of equality of the three coincident entries, since each matching has one separated pair. The stabilizer acts trivially on that quotient, a power series ring over $B$ by smoothness.

In the remaining case all four entries agree. Choose the same formal smooth coordinates at each copy of the common rational point. Thus the completed upstairs ring is
\[
       B[[x_{ij}:1\le i\le4,\ 1\le j\le r]],
\]
with $r$ the relative dimension there, and $I_{i\ell}$ is generated by $x_{ij}-x_{\ell j}$. The permutations exchange the four rows. The following calculation proves the claim.

To justify the coordinate description, take an \'etale parameter system over the base at the rational point. The completed local ring is the completed polynomial algebra over $B$ at that section of the special fiber. The same \'etale chart on the two factors identifies the diagonal in the completion with the coordinate diagonal, since the diagonal of an \'etale morphism is open and the given pair belongs to it. Thus the six ideals are described simultaneously, a stronger assertion than simply knowing the abstract completed rings of the six diagonals.

The flatness check descends along the local extensions just used. More explicitly, for an injection of a finitely generated ideal of $A$ into $A$, the kernel after tensoring with the original stalk vanishes if it vanishes after the faithfully flat local change on that stalk. This latter vanishing follows by flatness of $B$ over $A$ and flatness of the resulting module over $B$. The same argument applies to completion of the ambient local ring. This explains why it suffices to compute the completed modules even when the stalk is not finite over the base.

\subsection{The integral calculation}

Use total multidegree $\alpha\in\mathbb N^r$, counting occurrences of each column across all four rows. Write $F(a,b,c,d)$ for the class of the monomial of row exponents $a,b,c,d$ with sum $\alpha$. These symbols are symmetric in their four indices. The other relations say that
\[
 F(a,b,c,d)-F(a',b',c,d)
 =
 F(a,b,c',d')-F(a',b',c',d')
\tag{3.2}
\]
whenever $a+b=a'+b'$ and $c+d=c'+d'$. Indeed in two rows the diagonal ideal in each multidegree is generated by the differences of monomials of that multidegree, since all map to the same monomial. Multiplying two such differences gives exactly (3.2), and permuting the rows handles all matchings.

Define
\[
 g(a,b)=F(a,b,c,d)-F(a+b,0,c,d)
\]
for $a+b\le\alpha$ coordinatewise. This is independent of the splitting of the remainder by (3.2). It is symmetric, $g(a,0)=0$, and
\[
 g(a,b)+g(a+b,c)=g(b,c)+g(a,b+c)
\]
for $a+b+c\le\alpha$, by merging three entries in the two possible orders.

Set $h(0)=0$ and recursively $h(a+e)=h(a)-g(a,e)$ for unit vectors $e$. This gives $h(e)=0$. Swapping two consecutive unit steps leaves the sum unchanged by the identity and symmetry of $g$. All paths to the same index are related by these swaps. Induction on $|b|$ using the identity with $c=e$ gives
\[
                 g(a,b)=h(a)+h(b)-h(a+b).
\]
Consequently
\[
 F(a,b,c,d)=F(\alpha,0,0,0)+h(a)+h(b)+h(c)+h(d)-h(\alpha).
\tag{3.3}
\]
The module is free on $F(\alpha,0,0,0)$ and the $h(u)$ with $u\le\alpha$, $|u|\ge2$. Indeed assign arbitrary independent symbols to these generators. Formula (3.3) then satisfies all the defining relations and the recursion recovers the assigned symbols. This proves both spanning and independence without any division.

\begin{example}
For a single formal coordinate and total degree four the unordered distributions are
\[
  4000,\quad 3100,\quad 2200,\quad 2110,\quad 1111.
\]
Writing $F_0$ for the first class, the others are respectively
\[
\begin{aligned}
   &F_0+h(3)-h(4),\qquad F_0+2h(2)-h(4),\\
   &F_0+h(2)-h(4),\qquad F_0-h(4).
\end{aligned}
\]
In particular the relation between the last three classes is an integral second difference, even when the middle coefficient disappears on reduction. Solving for $h(2)$ by the last two classes works integrally. Solving for it by dividing the difference of the second and fourth entries of this display by two would lose that feature.
\end{example}

For several coordinates the calculation gives a rank formula for the multidegree module. Write $s(\alpha)$ for the size of the support of $\alpha$. Its rank is
\[
           \prod_j(1+\alpha_j)-s(\alpha).
\]
Indeed the rectangular set of possible $u$ loses its zero element and its $s(\alpha)$ unit vectors and gains the initial class. For $\alpha=0$ the formula also gives one. This formula is independent of the choice of base ring.

In the power series ring the quotient is the product of these multidegree modules. To see this, use the finite list of homogeneous generators of $K$ and the finite list of permutation difference operators. Each relation can be lifted separately in every degree and the coefficients assembled into power series. Products of free modules over a Noetherian ring are flat, for example by testing injections from finitely presented ideals into the ring and commuting their tensor products with products. This proves the claim.

\subsection{Passing to high powers}

Write $D$ for the diagonal ideal on $X^2$. For each matching $ij\mid k\ell$, its product ideal is $D\boxtimes D$ after reordering. Indeed $\mathcal O_{X^2}$ and the diagonal quotient are base-flat, so $D$ is base-flat and the exterior tensor product injects into the structure sheaf by applying the inclusions one factor at a time.

There is a presentation of $\mathcal C$ with target $q_*\mathcal O_{X^4}$. The sources are the three direct images of product ideals by inclusion and copies of $q_*\mathcal O_{X^4}$ by the permutation differences. Twist by $\mathcal O_P(m)$. For all large $m$, global sections give the same cokernel by Serre vanishing on the kernel and image of this fixed presentation map. Moreover $H^0(P,\mathcal C(m))$ is finite free and commutes with base change by flatness, Serre vanishing and cohomology and base change.

For such $m$, sections of $L^m$ and of $D\otimes (L^m\boxtimes L^m)$ are finite free with higher cohomology vanishing and commute with base change, by the same argument. The latter sections are
\[
        T_m=\ker\big(V_m\otimes V_m\to H^0(X,L^{2m})\big),
\]
and this map is surjective by vanishing on the twisted diagonal ideal. The product formula for sections here and on four factors follows by the projection formula and flat base change, or by tensoring flat Čech complexes with cohomology free in degree zero only.

The target of the presentation on sections is therefore $V_m^{\otimes4}$. The permutation differences turn it into $\operatorname{Sym}^4 V_m$. Each matching contributes the image of $T_m\otimes T_m$, which in this symmetric power is precisely $U_m U_m$ since $T_m$ maps onto $U_m$. Thus (3.1) equals $H^0(P,\mathcal C(m))$. The multiplication kernel $U_m$ commutes with base change by surjectivity and freeness of the target, and (3.1) does so by right exactness. This proves the theorem.

A detail concerning the passage to sections is worth emphasizing. We use the cokernel of a single map, with source a direct sum of the individual product ideals and the permutation summands. We never require that the space of sections of the sum of the ideals be generated by the sections of the individual ideals in all twists. In the large twists under consideration the two short exact sequences for the kernel and image ensure exactly the required surjectivity and exactness.

For clarity, the comparison of tensor and symmetric kernels on two factors is the exact sequence
\[
 \ker(V_m^{\otimes 2}\to\Sym^2 V_m)
       \longrightarrow T_m\longrightarrow U_m\to0 .
\]
If a symmetric quadratic equation belongs to $U_m$, every tensor lift has zero product on $X$, so belongs to $T_m$. Thus no choice of splitting of the symmetric square in tensor space is involved. Passing to two copies gives all products, including squares of individual quadrics in characteristic two.

\subsection{Use on an embedded deformation space}

Suppose now that a smooth projective variety $X_0$ over a field has ample canonical bundle and $H^1(X_0,\mathcal O_{X_0})=0$. Fix a sufficiently large $s$ so that $L_0=\omega_{X_0}^s$ is very ample with $H^{>0}(X_0,L_0)=0$. Take for $A$ the local ring at its full embedding on the projective Hilbert scheme over the integers and for $X$ the universal embedded family there. The family is smooth by flatness, smoothness on the closed fiber and properness. Use the theorem with the restriction $L$ of the hyperplane bundle.

For every sufficiently large $m$, on the projective Hilbert scheme of the full embedding by $L_0^m$, (3.1) for the varying embedded ideal is locally free near this point. To verify this, test on all Artin local quotients by powers of the maximal ideal of the new Hilbert local ring. The deformed family is smooth. Its hyperplane bundle agrees up to isomorphism with the $sm$-th canonical power, since both lift the same line bundle and lifts are unique up to isomorphism by $H^1(\mathcal O)=0$ across successive small extensions. The $s$-th canonical power on this family admits a lifted basis of sections by the chosen vanishing. This gives a closed embedding lifting the original low embedding, by the relative very ampleness criterion over an Artin local base. Hence the family comes by pullback from the low Hilbert local ring with this choice of frame. Its high system is complete by vanishing and Nakayama, and changing basis has no effect on (3.1). The theorem gives freeness over each test quotient.

Finally near the high point the sections in degrees one and two are bundles and the multiplication map is surjective, by vanishing and the diagonal argument on the special fiber. Thus (3.1) is a finitely presented cokernel commuting with the test quotients. Lift a residue basis to generators at the local ring. Every relation vanishes modulo every power of the maximal ideal because each test quotient is free of that rank. Krull intersection gives freeness there, and shrinking gives the asserted bundle. 

Here is a more explicit verification of the lifting argument. If $B'\to B$ is a small extension of Artin local rings with kernel $M$ annihilated by the maximal ideal, the kernel sheaf on units for a flat deformation is $1+M\otimes\OO_{X_0}$. It is the additive sheaf $M\otimes\OO_{X_0}$ under subtraction of one. The possible discrepancy of two lifted line bundles comes from its first cohomology, which vanishes. We do not need the second cohomology to vanish. Existence is supplied by the relative canonical line bundle itself.

A lifted system of sections generates by Nakayama's lemma. Its morphism to projective space is proper and quasi-finite since its special fiber is a closed immersion and the base is Artinian local. It is therefore finite, and surjectivity of the map from the ambient structure sheaf to the direct image follows on reduction and then by Nakayama's lemma. This proves the claimed closed immersion. We take the lifted basis to reduce to the original basis so that the point of the lower Hilbert scheme is the specified one.

This argument keeps the first projective embedding fixed while the exponent varies. Applying a large-twist theorem directly to the universal family of the high embedding would allow its threshold to depend on that embedding. Such an argument would not give the fourth-degree assertion needed here.

\section{Quadrics and cubics of a surface}\label{surface}

\subsection{The geometric input}

We use the surface case of Vakil's Murphy's law theorem \cite[Theorem 1.1, M2, and Theorems 4.4--4.5]{vakil} with the incidence result of Lee and Vakil \cite{lee}. More precisely the surface in the construction is smooth and geometrically connected, has very ample canonical bundle, satisfies $H^1(X,\OO_X)=0$, and its deformation space has the prescribed singularity type. The incidence version over the integers is important. A realization only over a field of the same characteristic could not distinguish $\ZZ/(p)$ from $\ZZ/(p^2)$. The regularity assertion about $H^1$ is part of Vakil's construction, not a general assertion about surfaces of general type. We use this published surface theorem as an input, as in \cite[proof of Theorem 1.2]{erman}.

We explain the passage to an embedded realization. In a smooth proper deformation the relative canonical bundle commutes with pullback. A high power has vanishing higher cohomology at the point and gives a complete embedding. Choosing a basis of sections is smooth locally on the family. Conversely, the hyperplane bundle in an embedded deformation agrees with that canonical power on all Artin tests by the uniqueness argument of Section~\ref{square}. The given sections form a basis by base change and Nakayama. Thus the forgetful map from the embedded deformations to the surface deformations is smooth there. Equivalently one can pull the embedded Hilbert chart back to a smooth local atlas for the surface stack. The projection to the atlas satisfies the infinitesimal lifting criterion by lifting the sections, and the projection back to the chart is smooth by base change. These comparisons are locally of finite presentation. This is the complete-linear-system version of the argument of \cite[Section 4.6]{vakil}.

Take first a complete embedding by a sufficiently large power of $\omega_X$ for which the coordinate ring agrees with the section ring. Such an embedding can be obtained by taking a high Veronese of a very ample embedding. Indeed the sections of all sufficiently high twists come from the ambient space by vanishing for its ideal, and products of degree $c$ monomials span every degree divisible by $c$. Increase the exponent further by taking high powers of this fixed system.

Let $V$ be the vector space of linear forms for the final embedding, $m=\dim V$, $S=\Sym V$, and $I$ its saturated ideal. Put
\[
  R=S/I,\quad U=I_2,\quad H=I_3,\quad u=\dim U.
\]
By Bruns, Conca and R\"omer \cite[Corollary 5.3(a)]{bcr}, a sufficiently high Veronese of the fixed standard graded coordinate ring has index at least two in every characteristic. In particular $I$ is generated by $U$ and its first syzygy module is generated in degree three. We only use these two consequences of the index bound.

The intersection of the requirements imposed on the exponent is cofinal. Indeed Section~\ref{square} gives local freeness of $S_4/U^2$ in the embedded Hilbert family for every sufficiently large exponent, where $U^2$ denotes the image of the products. The positive-degree pieces $R_i$ for $i\le5$ are bundles near the point by vanishing and base change for the sheaves $\OO_X(i)$ and surjectivity at the point. The maps from the multiples of the quadratic equations to the degree-$i$ ideal bundles are surjective locally by Nakayama for $2\le i\le 5$.

\subsection{Two rigidity calculations}

Write $K=\ker(V\otimes U\to H)$. For a map $\alpha$ on $U$ with values in a polynomial degree write
\[
           k(\alpha)=\sum_j l_j\alpha(u_j)
       \quad\text{if}\quad k=\sum_j l_j\otimes u_j\in K .
\]
An element $c\in V^*$ defines the degree-lowering derivation $\partial_c$ sending $v$ to $c(v)$ on $V$.

\begin{prop}\label{rig}
For sufficiently high powers, the maps $\alpha:U\to V$ for which $k(\alpha)\in U$ for all $k\in K$ are precisely $\partial_c|_U$ for unique $c\in V^*$. The only map $\alpha:U\to\kappa$ to the ground field with $k(\alpha)=0$ for all $k$ is zero.
\end{prop}
\begin{proof}
In degrees $-i$, $i=1,2$, these conditions are exactly the compatibility conditions for a map $I\to R$, since the linear syzygies generate. Sheafification injects this Hom space into $H^0(N_{X/\PP}(-i))$. Indeed a map which is zero as a sheaf map has images killed by powers of the irrelevant ideal, and $R$ has no such elements by saturation. Maps out of the ideal sheaf into $\OO_X(-i)$ factor through the conormal sheaf.

For both $i$, the groups
\[
 H^1(\OO_X(-i)),\quad H^0(T_X(-i)),\quad H^1(T_X(-i))
\]
vanish by Serre duality on a smooth surface and Serre vanishing in the original fixed polarization. The normal sequence therefore identifies the desired normal sections with $H^0(T_{\PP}|_X(-i))$. The restricted Euler sequence is
\[
 0\to\OO_X(-i)\to V^*\otimes\OO_X(1-i)
   \to T_{\PP}|_X(-i)\to 0 .
\]
The middle term has space of sections $V^*$ for $i=1$ and zero for $i=2$. The left term has no sections and its first cohomology vanishes. In degree $-1$ the constant vectors in the Euler sequence act on defining equations by differentiation, as is seen by substituting $v+\epsilon c(v)$ into a polynomial. This realizes every section and proves uniqueness.
\end{proof}

For the numerical condition used below observe that $\dim R_2=O(m)$ by the Hilbert polynomial of the fixed surface. Consequently $u=m(m+1)/2-O(m)$ and
\[
               \dim K\ge m u-\binom{m+2}{3}.
\]
The right side grows as $m^3/3$. Take $m\ge6$ and $\dim K>u+1$.

\subsection{Recovering the projective Hilbert chart}

The following comparison is scheme-theoretic. Grassmannians below use fixed ranks given by the dimensions of the indicated subspaces.

We recall why the incidence of subbundles of the indicated ranks
\[
                 U'\subset S_2,\quad H'\subset S_3,\quad V U'\subset H'
\tag{4.1}
\]
has the source singularity at $(U,H)$. Near the point the product surjects onto $H'$. Its kernel $K'$ is locally free. For every $j\ge3$ the complex
\[
          S_{j-3}\otimes K'\longrightarrow S_{j-2}\otimes U'
                         \longrightarrow S_j
\]
is exact in the middle in the residue field by linear presentation. Lifting a basis of the first image and complementary elements mapping independently under the second arrow gives a basis in the middle over the local ring, so the last image is a direct summand. The quotient is flat degree by degree there, giving a flat projective family. Shrink to a neighborhood using openness of flatness and properness. Conversely the degree-two and degree-three subbundles on the Hilbert scheme recover (4.1). The quadrics generate the ideal sheaf nearby by Nakayama and properness, and the recovered subbundles agree by inclusion and equal ranks. This gives the asserted local identification over the integers.

Here the assertion about the complex is Lemma~\ref{middle}. For the passage from all degrees to a projective family, localization at a homogeneous coordinate followed by taking degree zero is a filtered colimit of the degree pieces. It preserves flatness over the local base. The nonflat locus in the universal closed projective subscheme therefore misses the entire fiber and its closed image can be removed from the base. The flat family has the desired Hilbert polynomial on a neighborhood. In the other direction the quotient bundles of degrees two and three commute with base change. Thus the incidence subbundles map into the recovered ideal bundles even on nilpotent test schemes. Equality follows from the determinant of the inclusion being a unit at the chosen point.

We have obtained a finite presentation of the input type by the rank of $V\otimes U'\to S_3$. At the chosen point the linear presentation condition supplies flatness of all higher degree pieces on this presentation. It is unnecessary to impose equations for any higher syzygy modules.

\section{Detecting the old equations}\label{detection}

We now prove the first of two existence theorems for quintics. In this section all vector spaces are over a field, and all generic rank tests may be made after extending to its algebraic closure. We recall the hypotheses to make the linear algebra independent of the construction of the surface.

Use $S=\operatorname{Sym}V$ with $\dim V=m\ge6$. Let $U\subset S_2$ generate the saturated, linearly presented ideal of a surface $X\subset\mathbb P(V^*)$. Write
\[
 K=\ker(V\otimes U\to S_3),\qquad R=S/(U),
\]
\[
 Z=\langle z_1,\ldots,z_n\rangle,\qquad T=S[Z].
\]
Assume $\dim K>u+1$ with $u=\dim U$, as holds for sufficiently high complete embeddings by powers of a fixed ample line bundle. Indeed $\dim R_2=O(m)$ by the Hilbert polynomial and $\dim K\ge mu-\dim S_3$ then grows cubically. For $v:U\to T_2$ write $k(v)=\sum l_j v(u_j)$ for $k=\sum l_j\otimes u_j\in K$.

\begin{theorem}\label{detectthm} For sufficiently large powers $n$ of four and general $F\in (R[Z]_5)^*$, the equations
\[
          F\big((k(v)+h(k))q\big)=0
       \quad(k\in K,\ q\in\operatorname{Sym}^2Z)
\tag{5.1}
\]
on $v:U\to V Z\oplus\operatorname{Sym}^2 Z$ and $h:K\to R_3$ have just the following solutions. The pure new part and $h$ vanish, and each coefficient $w_i:U\to V$ at $z_i$ satisfies $k(w_i)\in U$ for every $k\in K$. General means on a nonempty open over the algebraic closure in any characteristic.
\end{theorem}

In this display $k(v)$ is read modulo $(U)$ after multiplying, and $h(k)$ may be represented by any cubic lift. The equations depend only on those classes. We give a block description of the matrix before proving the rank assertion.

The summand of $F$ on $R_i\otimes\Sym^{5-i}Z$ will be called its $(i,5-i)$ part. The column for a coefficient of the pure new quadratic part of $v$ uses the $(1,4)$ part of $F$. The columns for the mixed part of $v$ use $(2,3)$, and those for $h$ use $(3,2)$. In particular we can arrange the first set of columns without constraining the other two. But different outputs of the first set do share coefficients because multiplication is symmetric. The proof below handles the coincidences within that set.

For example, the coefficient of $z_i^2z_j^2$ is read both in the equation at $z_i^2$ on the unknown at $z_j^2$ and in the equation at $z_i z_j$ on the unknown at $z_i z_j$. At a squarefree monomial of degree four there are three partitions into pairs and two orientations of each. A test using independent generic blocks at all these positions would address a different linear problem.

\subsection{An intersection of images}

For $b\in V^*$ define $A(b):U^*\to K^*$ by $A(b)t(k)=\sum b(l_j)t(u_j)$. For $[b]\notin X$ the kernel is the line generated by $q_b$, evaluation at $b$ on $U$. Indeed the linear presentation sheafifies to a presentation of the ideal sheaf, which is the unit ideal away from $X$. Thus the images $B_b$ have constant dimension $u-1$ there.

Their intersection for general $b$ is zero. Restrict to a general projective plane disjoint from $X$. For the image bundle $\mathcal B$ inside the constant bundle $K^*$ we have
\[
 0\to\mathcal O(-3)\to U^*\otimes\mathcal O(-1)\to\mathcal B\to0
\]
by the quadratic evaluations. There are no global sections since $H^1(\mathcal O(-3))=0$ on the plane. A constant vector in the images on a dense open belongs to them everywhere off $X$ by constant rank, proving the assertion.

The vectors $A(c)q_b$ for independently varying $b,c$ span $K^*$ since evaluations span $U^*$ and $K\subset V\otimes U$. Thus for general independent choices $p,b,c$ the space
\[
                         B_p+\langle A(c)q_b\rangle
\tag{5.2}
\]
has dimension $u$. The intersection of these spaces for general triples is zero, since for each general $p$ the added lines are not all equal modulo $B_p$. Finitely many general triples suffice by dimension descent.

Here is an explicit dimension argument for the last step. Fix general $p$. The quotient by $B_p$ has dimension $\dim K-u+1>2$. Since the vectors $A(c)q_b$ span before projection, their nonzero projections cannot lie on one line on a dense open. The intersection of the lines in the quotient is therefore zero. For a vector belonging to (5.2) for general triples, this proves membership in $B_p$ for general $p$. The plane calculation finishes the argument. The plane exists since a general two-plane misses a surface in projective dimension at least five.

Starting with $K^*$, as long as the current intersection contains a nonzero vector, choose a triple whose space misses that vector and has dimension $u$. Each choice drops the dimension. Thus $d_K=\dim K$ triples suffice. Viewed as a condition on $d_K$ triples of full individual dimension, vanishing of this intersection is open by testing injectivity of the map into the sum of the quotients.

\subsection{Quartics on the new variables}

Denote the pure new part of $v$ by coordinates $t_{ij}\in U^*$ on unordered pairs, allowing equal indices. Each output $q=z_i z_j$ of (5.1) is a vector in $K^*$. A quartic monomial $z_i z_j z_k z_l$ assigned the value $b\in V^*$ in the $(1,4)$ block of $F$ contributes $A(b)t_{kl}$ to that output, without multinomial coefficients.

Identify the indices with an affine space over the four-element field for the finite design only. Its lines partition the pairs into groups of six, each group all edges of a four-set $H$. Assign
\[
 z_i^4\mapsto b_i,\qquad z_i^2z_j^2\mapsto \epsilon b_{ij}\ (i\ne j),\qquad
 \prod_{i\in H}z_i\mapsto \epsilon^2 c_H
\]
and all other quartics zero, using general vectors. Diagonal and off-diagonal outputs do not mix.

The diagonal subsystem on $t_{ii}$ is injective over the Laurent series field. Otherwise normalize a solution to have nonzero reduction. The constant term at $i$ has the form $a_i q_{b_i}$. At first order
\[
                  \sum_{j\ne i}a_j A(b_{ij})q_{b_j}\in B_{b_i}.
\]
This system on the $a_j$ is injective for general choices. To test its rank use just a perfect matching and set all nonmatching $b_{ij}$ to zero. Each matched contribution is nonzero modulo $B_{b_i}$ by (5.2), simultaneously in both orientations. This separate minor test does not constrain any subsequent generic choices.

For an edge $e=\{i,j\}$ let $e'$ be its opposite in $H$. After dividing the off-diagonal pure new columns by $\epsilon$ the map is
\[
             t\longmapsto\big(A(b_e)t_e+\epsilon A(c_H)t_{e'}\big)_e .
\]
In each edge domain choose a complement to $q_{b_e}$ and rescale the remaining basis vector $q_{b_e}$ by $1/\epsilon$. The resulting columns are regular and at zero give an injective map with image the direct sum, over edges, of
\[
                    B_{b_e}+\langle A(c_H)q_{b_{e'}}\rangle .
\tag{5.3}
\]
This follows from (5.2) for each edge. Although some parameters recur, each individual triple is general and the finitely many nonempty open conditions intersect.

The two uses of $\epsilon$ have separate purposes. On the diagonal, the coefficient at order one detects a vector whose reduction was in the kernel. More explicitly write $t_{ii}=a_iq_{b_i}+\epsilon t_i^{(1)}+\cdots$. The coefficient $A(b_i)t_i^{(1)}$ vanishes on projection modulo $B_{b_i}$. The matching then forces every $a_j=0$, contradicting the normalization. For the off-diagonal system we change the source basis over the Laurent series field and specialize the resulting regular matrix. A column involving $q_{b_e}$ in its own row contributes zero there identically. The only nonzero limit from that column is at the opposite edge. This accounts for the independent lines in (5.3).

Since the diagonal and off-diagonal pure new variables are disjoint, there is no need for the changes of basis to agree on them. The coefficients $b_{ij}$, on the other hand, really are shared. The matching proves the nonvanishing of one minor polynomial in these shared parameters. We intersect its nonvanishing set with the open sets for the other tests. We do not keep the nonmatching coefficients zero.

\subsection{Reading the mixed and old parts}

Of the affine line directions choose those having nonzero first coordinate. Normalize the first coordinate of their direction vectors to one, and assign to each direction one of the four field elements, evenly often. In each such line take the triple remaining after omitting the point with the assigned first coordinate. Thus each vertex occurs in $3n/16$ triples for $n\ge16$. Each pair belongs to at most one triple.

For each triple $\{i,j,l\}$ assign a general coefficient $C\in R_2^*$ to $z_i z_j z_l$ in the $(2,3)$ block. Its contribution at edge $\{j,l\}$ is precisely the functional $k\mapsto C(k(w_i))$ on $K$. Use no other cubic monomials of the new variables in that block. On lines of directions with zero first coordinate choose one edge per line, and give it a general coefficient in $R_3^*$ in the $(3,2)$ block. These give the evaluations of $h$ and have disjoint outputs from the triples. Neither assignment changes the diagonal subsystem.

For the counts, write $n=4^s$, $s\ge2$. Normalized directions are $(1,d_2,\ldots,d_s)$, of which there are $n/4$. A point occurs once for each direction except for the $n/16$ choices assigned its own first coordinate. The directions with first coordinate zero number $(n/4-1)/3$, each giving $n/4$ lines. Thus the number of reserved edges is
\[
                   \frac{n(n-4)}{48}.
\]
To have enough tests it suffices for this number to be at least $d_K\dim R_3$, and for $3n/16$ to be at least $d_K\dim R_2$. These inequalities are attainable for the fixed surface. The field of four elements indexes a set with a collection of four-element subsets. There is no map from that field to the coefficient ring in the construction.

At $\epsilon=0$ in the rescaled off-diagonal matrix, the contributions just described must belong to (5.3) at their respective edges. For a fixed vertex the opposite edges of its triples lie on distinct lines, so the parameters defining (5.3) there are independent. The resulting test forces $k(w_i)=0$ in $R_2$ for every $k$. Indeed specialize the $C$'s in groups to successive basis functionals, repeating each sufficiently often to have zero intersection of (5.3) in each group. This is possible for large $n$ by the intersection calculation. Injectivity on a fixed complement of the indicated kernel is open, so it holds simultaneously for general choices at every vertex. The same argument with the reserved edges and a basis of $R_3^*$ gives $h=0$. The pure new columns were already independent. The resulting full rank modulo the stated solutions persists before specializing $\epsilon$, and then for general $F$ by minors. 

For completeness the contribution of the mixed variables to a triple $\{i,j,l\}$ at $\{j,l\}$ is $k\mapsto C(\sum l_a w_i(u_a))$, with $w_i$ the coefficient of $z_i$. No second vertex contributes there, because a pair occurs in at most one triple. The three edges do share $C$, but for the rank test at a single vertex each chosen line can carry an independently specified $C$. Taking the intersection of the finitely many rank opens, one for each vertex, is valid because the full parameter space is irreducible. The same reasoning works for the reserved edges. In particular no assertion of probabilistic independence between tests at different vertices is required.

The specialization proves that a minor is nonzero over the Laurent series field. As a polynomial in the original coefficients it is therefore nonzero. The advertised kernel is always contained in the solution space, since $k(w_i)$ is zero modulo $U$ there. The upper bound obtained by the minor proves equality, in every characteristic.

\section{The square of the apolar ideal}\label{apolar}

There is a useful precedent for testing deformations by a square. Szafarczyk \cite[Theorems 1 and 2]{sz} proves a small tangent space condition for general cubics in characteristic zero in six and in at least eight variables. It gives smooth points on elementary components and is formulated using the Hilbert function modulo the square of the apolar ideal. Our task differs in two respects. The degree-two annihilator is prescribed before we choose the inverse system, and we only minimize the pieces above the socle degree. The degree-preserving directions can carry arbitrarily complicated obstructions.

For a functional $F\in T_5^*$, extend by zero on the other degrees and set
\[
             J=\Ann F=\{g:F(gT)=0\}.
\]
The quotient has a perfect pairing by multiplication followed by $F$. In fact the radical of the pairing on $T$ is exactly $J$, and $T_{\ge6}\subseteq J$. The graded pieces in complementary degrees are dual. If $F$ is nonzero then the top degree is one-dimensional, and every nonzero homogeneous element below that degree has a nonzero multiple in the top degree. It follows that the quotient is local Gorenstein of socle degree five.

We write $D_c F$ for the functional $g\mapsto F(\partial_c g)$ in degree six. This is the transpose of a derivation and raises the degree on functionals. In particular $D_c F$ kills products of two annihilators by the product rule. We shall prove that there are no further functionals with that property, subject to the following hypotheses.

Use $S=\operatorname{Sym}V$, $U\subset S_2$, $R=S/(U)$, $Z$ of dimension $n$, $T=S[Z]$, and $W=V\oplus Z$. We assume $R$ is the homogeneous coordinate ring of a geometrically integral nondegenerate projective variety, its ideal is linearly presented, and for
\[
                 K=\ker(V\otimes U\longrightarrow S_3)
\]
the following two rigidity properties hold.

\begin{itemize}\item Maps $\alpha:U\to V$ with $\sum l_j\alpha(u_j)\in U$ for every $\sum l_j\otimes u_j\in K$ are exactly the derivatives $\partial_c|_U$ for constant $c\in V^*$, with $c$ unique.
\item Maps $\alpha:U\to k$ with $\sum l_j\alpha(u_j)=0$ for every such relation vanish.\end{itemize}

\begin{theorem}\label{apolarthm} For all sufficiently large $n$ a general functional $F\in(R[Z]_5)^*$ has apolar ideal $J\subset T$ with $J_2=U$, with quotient of Hilbert function
\[
             (1,N,b,b,N,1),\qquad N=\dim W,\quad b=\dim T_2-\dim U,
\]
and with
\[
         (T/J^2)_6^*=\{D_c F:c\in W^*\},
\]
\[
\dim(T/J^2)_6=N,\quad (T/J^2)_{\ge7}=0.
\tag{6.1}
\]
Here apolarity is contraction, so the statement works in arbitrary characteristic. We take general points over the algebraic closure. The degree-six calculation must include the products $U J_4$, in addition to the square of the cubic kernel.
\end{theorem}

The lower bound in degree six is thus intrinsic once independence of translations has been checked. To prove the upper bound we construct a special example, compute a quotient of its pure new polynomials, and then show that the mixed terms contribute precisely the old translations. The vanishing beginning in degree seven will use a second example.

\subsection{What must be imposed on the new variables}

Write $P=\operatorname{Sym} Z$. We construct a quintic $f$ on the new variables, $\dim V$ quartics $g_a$ and $\dim R_2$ cubics $h_b$, all understood as functionals. Consider the map on $P_3$ whose coordinates are
\[
     f(-\,p)\quad(p\text{ a quadratic monomial}),\qquad
     g_a(-\,z_i),\qquad h_b(-).
\tag{6.2}
\]
Write $L$ for its kernel. The map is onto, the quartics are independent, and we will have
\[
   (P_6/L^2)^*=\{D_c f:c\in Z^*\}\quad\text{of dimension }n,
\]
\[
   (P_5/L P_2)^*=\langle f\rangle .
\tag{6.3}
\]

Here is a block construction and proof. Words are multisets of the $n$ letters. Use a color for each functional, of block length five, four or three according to its degree. Its values are one on chosen blocks of that color and zero elsewhere. A request consists of a color and a partner word $P_0$ of length the block length minus three, possibly empty. Require the following.

\begin{enumerate}\item No two colored blocks share a three-letter word, counting different colors as different blocks.
\item For each request and each set $D$ of at most $20$ letters containing the support of $P_0$, some block $P_0 X$ of the requested color has $X$ squarefree of length three outside $D$. Any three-letter word on $D\cup X$ using a letter of $X$ which occurs in any block occurs in $P_0 X$ itself. Call such a completion fresh.
\item For every letter $e$ the five-letter blocks avoiding $e$ are connected, among themselves, by steps sharing a two-letter word.\end{enumerate}

Here a word divides another if every multiplicity is at most the corresponding multiplicity. Repeated letters are essential. For instance, even if every squarefree pair has a completion, this gives no coordinate vector for the row testing $z_i^2$ unless repeated letters are allowed in the blocks. Condition 1 refers to distinct colored blocks. Several ways of picking the same submultiset inside a block count only once.

The forbidden set in condition 2 is a set of letters. When a word has a repeated letter in this set, every occurrence is forbidden in the completing triple. A partner may itself contain repetitions. Freshness tests every triple with multiplicities on the indicated support. This is stronger than just asking that no competing block meet $X$ in three letters.

\subsection{Existence of the blocks}

We give the probability estimates explicitly. All constants below may depend on $m$ and $\dim R_2$, which are fixed before $n$ tends to infinity. The sample space has one Bernoulli variable for every possible block of each color. A conflict is an unordered pair with a common triple. An extension of a specified triple has at most two remaining positions to be filled. Hence there are $O(n^2)$ possible neighbors of any block in the conflict graph.

For completeness these conditions hold for all sufficiently large $n$. Select colored blocks independently with probability $n^{-3+1/4}$ and discard both endpoints of any conflict in condition 1. Constants below may depend on the fixed number of colors. A fixed triple has expected $O(n^{-3/4})$ selected extensions. Each request has expected $O(n^{1/4})$ selected completions and $\gg n^{1/4}$ squarefree completions outside a specified forbidden set. Here and below the last lower bound refers to the expected selected count. By the binomial lower tail and a polynomial union bound, every such list has $\gg n^{1/4}$ selections with probability tending to one.

For clarity take $M=200$. No block has $M$ distinct selected conflicting neighbors with high probability, by the union bound $O(n^5)(O(n^{-3/4}))^M$. For a fixed request the expected number of ordered selected conflicting pairs starting at a completion is $O(n^{-1/2})$. For a fixed request and $D$, the same estimate holds for ordered pairs starting at a squarefree candidate outside $D$ and ending at a different block spoiling freshness, since only boundedly many triples need testing. In either case the probability of $M$ pairs with all endpoints distinct is at most $(O(n^{-1/2}))^M$ by independence. There are $O(n^{22})$ lists. Endpoints of a maximal matching therefore bound the number of deleted completions per request by $2M(M+1)$, using their closed conflict neighborhoods. Surviving completions of a given request need not be disjoint for the shorter colors. However for a fixed request and letter the expected number of candidate completions containing that letter in the completing triple is $O(n^{-3/4})$. The same list bound gives fewer than $M$ such selections simultaneously for all requests and letters. Each endpoint of a maximal matching of spoiler pairs therefore accounts for at most $1+5M$ candidates, since a spoiler meets the completing triple. This leaves fresh completions.

We expand the two matching estimates. Put $\rho=n^{-11/4}$ and fix a request. There are at most $C n^3$ starting completions and for each at most $C'n^2$ possible second endpoints. For freshness, the latter count holds because the number of triples on at most 23 letters is bounded and a triple has at most $O(n^2)$ extensions. A spoiler must be different from the starting block. The expectation counting ordered selected pairs is at most
\[
                    CC'n^5\rho^2=CC'n^{-1/2}.
\]
For an ordered list of $M$ pairs with disjoint endpoints the selection probability is exactly $\rho^{2M}$. Ignoring the disjointness in the count of possible lists bounds the sum of these probabilities by $(CC'n^{-1/2})^M$. The argument would fail if shared endpoints were allowed in the probability calculation.

Now take a maximal matching among selected spoiler pairs for a given list. Each remaining selected pair has an endpoint in its support of size at most $2M$. A fixed endpoint can itself start at most one candidate for this request. If it ends a spoiler pair it meets the completing triple in at least one letter. Each of its at most five letters occurs in fewer than $M$ selected completing triples for the request, except on the excluded event. Thus the number of spoiled candidates is bounded independently of $n$. This argument treats even candidates from the cubic colors with empty partner. Discarding further blocks can only remove possible spoilers from a surviving candidate.

The lower-tail estimate used here can be seen directly. For a sum $B$ of independent indicators of mean $\mu$,
\[
  \Pr(B\le\mu/2)
     \le e^{\mu/2}\mathbb E(e^{-B})
     \le \exp\big((e^{-1}-1/2)\mu\big).
\]
Since $\mu$ for the allowed squarefree completions is bounded below by a positive constant times $n^{1/4}$, all polynomially many lists have more than the constant losses just bounded with probability tending to one.

\subsection{Connectivity after deletions}

For connectivity fix $e$ and use the squarefree pairs avoiding it as vertices. A cut of smaller size $j$ has $\gg j n^2$ disjoint pairs of vertices across it, since each vertex meets only $O(n)$ others. Each extends in $\gg n$ ways to a squarefree five-letter block avoiding $e$, with bounded overcount. The mean number of selected crossing blocks is $\gg j n^{1/4}$. The binomial lower tail summed over at most $n^{2j+1}$ choices at each $j$ shows that all cuts retain a crossing after $O(j)$ deletions incident to the smaller side, as required by the preceding bound per request. Any nonsquarefree block avoiding $e$ joins this system through one of its two-letter subwords by freshness, using a completion avoiding $e$ and containing a squarefree pair. This proves the three conditions.

To clarify the cut argument, the vertices on the larger side number at least $\binom{n-1}{2}/2$. For each pair on the smaller side at most $2n$ vertices meet it. After choosing two disjoint endpoints across the cut, there are $n-5$ choices for the fifth letter avoiding $e$ and those endpoints. A squarefree five-block is counted a bounded number of times, so the binomial count is over distinct blocks. Its failure probability for a fixed cut is bounded by $\exp(-c j n^{1/4})$. Summing the resulting geometric series times $n$ gives a quantity tending to zero. Each deleted crossing block contains a pair on the smaller side, for which the deletion bound per request applies. This proves the assertion simultaneously for every excluded letter.

A squarefree block joins all ten of its pairs in the corresponding graph. A path of pairs translates into a sequence of blocks sharing pairs by taking one block for each successive edge of the path. Thus connectivity on the pair vertices proves exactly the connectivity required on the blocks, including after adjoining the nonsquarefree blocks.

\subsection{Exchanges}

Call a triple good if it belongs to a block and bad otherwise. Its image in (6.2) is the coordinate vector of its unique request or zero, respectively. This proves surjectivity, and implies independence of the quartics by multiplying a proposed relation by a contraction letter. In degree six write $\equiv$ modulo $L^2$. If $A,A'$ and $B,B'$ respectively have equal images, then
\[
                 AB\equiv A'B+AB'-A'B'.
\tag{6.4}
\]
A single replacement is valid if the other factor is bad.

For a fresh completion $X$ of partner $P_0$ and a triple $B$ with support included in the forbidden set, $XB$ vanishes unless $P_0$ has length two and divides $B$. Indeed in all other cases choose a letter $b$ of $B$ in excess of its multiplicity in $P_0$. For $a\in X$, the triple $(B/b)a$ is bad because $B/b\ne P_0$ when the latter has length two, and otherwise is too long to divide it. The triple $(X/a)b$ is bad if $b$ is absent from $P_0$. Otherwise it has partner $(P_0/b)a$ in the same color. Using the bad factor replace it by a fresh completion of this new partner and repeat. The excess at $b$ persists while its multiplicity in the partner decreases. If $B$ was bad originally the same conclusion applies to any completion by a single replacement.

Here are details of the descent, since this is where repeated letters could produce extra classes. If $P_0$ does not divide $B$ and has length two, the equality $B/b=P_0$ is impossible for any choice of $b$. For a shorter partner length alone excludes equality or divisibility of $B/b$ into $P_0$. By freshness, the triple $(B/b)a$, which uses the new letter $a$, cannot be good outside the given block. It is therefore bad. If $b$ belongs to $P_0$, then $(X/a)b$ is good in that block and its new partner is $(P_0/b)a$. In the new opposite factor $(B/b)a$ the multiplicity of $b$ has dropped by one, exactly as in the partner. Its excess is unchanged. Also a deficit in another letter persists whenever the partner had length two and failed to divide $B$. We can replace $(X/a)b$ while holding the bad factor fixed. After at most two decreases the selected letter is absent from the partner and both new factors are bad. Their product belongs to $L^2$.

For a concrete repeated-letter instance take $P_0=bb$ and $B=bbc$. The partner divides $B$, so this is an exceptional word. Replacing $B$ by $bcc$ makes $c$ an excess letter absent from the partner. Both factors then become bad at once. For $P_0=bc$ and $B=bbb$ the excess letter $b$ occurs in the partner. One step changes the partner to $ca$ and the opposite word to $bba$. The second step works with $b$ absent from $ca$. This illustrates why just testing set containment would give the wrong exception.

Split an arbitrary word as $AB$. For two good factors with partners $P_0,Q_0$ choose $A'$ fresh avoiding the supports of both partners and both factors, then $B'$ fresh avoiding these and $A'$. The last term of (6.4) vanishes by the preceding observation, including for an empty partner. Each other term vanishes unless the corresponding partner has length two and divides the opposite factor. The bad-factor cases follow directly from the observation. Hence every word containing no five-letter block vanishes.

A word of length six contains at most one distinct five-letter block by condition 1. For given $e$, the classes of $Ee$ with $E$ a five-letter block avoiding $e$ all agree. Indeed for a step sharing $P_0$ write $E=AP_0$ and $B=P_0 e$. If $B$ is bad we can change $A$ directly. Otherwise in (6.4) take the same fresh $A'$ at both ends of the step and choose $B'$ as above. The term $AB'$ vanishes since the only exception would give another five-letter block containing $e$. Thus both ends give $A'B$. Use connectivity and call this class $V_e$.

If $e$ occurs $j>0$ times in $E$, split $Ee=AB$ with both halves containing $e$. They have partners $B/e,A/e$. In (6.4) with fresh replacements the last term vanishes and the other two are $e$ times blocks with smaller multiplicities, those in $B/e$ and $A/e$. Induction gives $Ee\equiv(j+1)V_e$. The functionals $D_c f$ kill $L^2$ by differentiation and give the coordinate functionals on the $V_e$ by uniqueness. This proves the first part of (6.3).

In degree five modulo $LP_2$ a triple can always be replaced by its fresh completion. For a good triple with partner $P_0$ and remaining pair $B$, if $B\ne P_0$ choose an excess letter $b$ of $B$. After fresh replacement $X$, change to $(X/a)b$ and remaining pair $(B/b)a$. The same descent in multiplicity kills the word, now without needing a bad second factor. Only the five-letter blocks remain. Blocks sharing a pair agree, and all five-letter blocks are connected since any two avoid some common letter for large $n$. The functional $f$ detects the common class. This proves (6.3).

The coefficient in the induction deserves attention. If $A$ and $B$ contain respectively $r$ and $s$ copies of $e$, then $r+s=j+1$. The fresh replacements with partners $B/e$ and $A/e$ leave multiplicities $s-1$ and $r-1$ in the two new blocks. The coefficients contributed by induction are $s$ and $r$. Their sum remains the correct coefficient if it is zero in the ground field. To choose these replacements include $e$ in the forbidden sets. Even the union of the supports of both factors, both partners, one fresh triple and the specified letter has size at most $6+4+3+1=14$.

In the connectivity step, a potential block from the partner of $B=P_0e$ would contain $e$, whereas $E$ avoids it. Two different size-five subwords of one size-six word share a size-four word, contradicting condition 1. To evaluate $D_c f$ on $Ee$ with $E$ avoiding $e$, deleting any letter other than $e$ leaves a distinct five-word and hence contributes zero. Deleting $e$ contributes exactly $c(e)$. In particular the independence test uses no nonunit multiplicity.

For degree five the descent uses the same excess rule with an opposite pair. If the partner is shorter than two, or has length two and differs from the pair, an excess exists. After replacing a good triple the factor $(X/a)b$ either is bad or has the changed partner. In the latter case replace it again, which is allowed modulo $LP_2$ regardless of the other pair. The chosen excess survives until the factor is bad. This proves that the computation controls all five-words, including those involving the extra colors.

\subsection{Restoring the old variables}

Take $F$ with parts in old degrees zero, one and two given respectively by $f$, the $g_a$ in a basis of $V$, and the $h_b$ in a basis of $R_2$. Higher old degrees can be zero. By (6.2) the pairing of $P_3$ with $(T/(U))_2$ is onto the full dual of the latter, with kernel $L$. Thus $J_2=U$, and every cubic can be replaced modulo $J_3$ by a pure new cubic. There are no linear annihilators by multiplication with a new variable. This gives the Hilbert function.

Let $G$ annihilate $(J^2)_6$. For $u\in U$ the functional $G(u\,{-})$ kills $J_4$, so there is a unique $\alpha(u)\in W$ with
\[
                       G(u p)=F(\alpha(u)p),\qquad p\in T_4.
\]
A linear syzygy, multiplied by arbitrary cubics, gives $\sum l_j\alpha(u_j)\in U$. The two rigidity properties applied to the old and new coefficients imply $\alpha(u)=\partial_c u$ for an old constant direction. Subtract $D_c F$, which annihilates $J^2$ by the product rule. Now $G$ kills $U T_4$. By (6.3) subtract a new translation to make $G$ zero on $P_6$ as well. New translations leave the normalization on $U T_4$ unchanged.

For $a\in V$, $G(a\,{-})$ on $P_5$ kills $L P_2$, since a cubic $a p$ with $p\in P_2$ can be replaced by a pure new cubic when multiplied by an element of $L$. Thus $G(a\,{-})=c(a) f$ there for a linear functional $c$. For $a,b'\in V$ and $p,q\in P_2$ replace $a p,b' q$ modulo $J_3$ by pure new cubics $A,B$. Expanding $G((a p-A)(b' q-B))=0$ gives
\[
             G(a b' p q)=c(a)F(b' p q)+c(b')F(a p q).
\]
Since $G$ kills $U T_4$, independence of the $g_a$ gives $\partial_c U=0$, hence $c=0$. Finally split every monomial of old degree at least two into two triples both of positive old degree. Apply the same two replacements. Every resulting term has lower old degree, so $G$ is zero by induction. This proves the degree-six assertion, including independence by the rigidity and the independent pure new translations.

We record the precise uses of the hypotheses in this argument. First, $T_4/J_4$ pairs perfectly with $W$ because there is no linear annihilator. For a nonzero linear annihilator $w$, multiplication by $z_1$ would put $wz_1$ in the old quadratic space $U$, which is impossible. Thus the vector $\alpha(u)$ is determined without choosing a lift from a further quotient.

Next, for a syzygy $k$ and an arbitrary $t\in T_3$ we have
\[
 0=G\left(\sum_j u_j l_j t\right)
   =F\left(\sum_j\alpha(u_j)l_j t\right).
\]
The coefficient of each $z_i$ in the resulting quadratic identity is zero, so the scalar rigidity assertion applies to each new coordinate of $\alpha$. The old part is handled by the other rigidity assertion. Subtraction of the corresponding $D_c F$ kills $UT_4$ since the term $F(u\partial_c p)$ already vanishes.

For the mixed terms, if $A$ represents $ap$ then $f(Aq)=F(apq)$ for every $q\in P_2$. This is the equality used in expanding the product of the two differences. Evaluating the resulting mixed formula on an old quadratic relation $u$ gives
\[
             F((\partial_c u)pq)=0
                     \quad (p,q\in P_2).
\]
Products $pq$ span $P_4$ and the quartics $g_a$ for a basis of $V$ are independent. Thus $\partial_c u=0$ as a linear form. Uniqueness in Proposition~\ref{rig} forces $c=0$. Finally for a word of old degree $j$ with $2\le j\le6$ one can put between one and three old letters in each triple, since every such $j$ is a sum of two numbers between one and three. Each replacement in the expansion lowers that count. This closes the induction without a condition on the higher old parts of the functional.

\subsection{Higher degrees}

The preceding rank conditions are open on the chart of full degree-two pairing. Independently, for general $F$ no nonzero linear map $a:W\to W^*$ satisfies
\[
            (D_{a(u)}F)(v p)=(D_{a(v)}F)(u p)
                \quad (u,v\in W,\ p\in T_5).
\]
To test the minor choose a basis of $W^*$ on the cone cut out by $U$, possible by geometric integrality and nondegeneracy, using also the new axes. Take $F$ to be the sum of evaluations there. Values and transverse first derivatives at the basis points are independent on quintics, using the fifth powers and fourth powers times a different variable in dual coordinates. By the product rule the vector $b(v)a(u)-b(u)a(v)$ at each basis point $b$ is therefore proportional to $b$. Hence $a$ sends $\ker b$ into its line for every such $b$. Each dual basis vector in $W$ lies in at least two such kernels, so $a=0$.

Intersect these two nonempty opens. Any functional in degree seven killing $W(J^2)_6$ has first contractions of the form $D_{a(u)}F$ by degree six. Symmetry gives the displayed system and thus the functional vanishes. All higher vanishings follow by multiplication. 

The last test also works in characteristic five. If $w_i$ is the dual coordinate of the $i$th chosen basis point, the monomial $w_i^4w_j$ for $j\ne i$ has value zero at all basis points. Its derivative at all but the $i$th is zero, and there it reads off the $j$th component of the direction. Apply the displayed symmetry with this quintic as $p$ and expand the two derivatives. The terms involving the values of $p$ vanish. We obtain precisely the vanishing of the $j$th component of $b(v)a(u)-b(u)a(v)$ at the $i$th point $b$. No radial derivative is needed.

The symmetry test used a sum of evaluations, which need not have the full degree-two rank. Its condition is the nonvanishing of a minor of a linear system in $a$, polynomial in the coefficients of $F$ on the whole affine space. The degree-six test is open on the nonempty full-rank chart, where $J_3$ and $J_4$ are bundles. Nonvanishing of the minors for the multiplication images and the $N$ independent derivatives makes this an open condition on the whole space as well. Their intersection proves the full assertion of this section.

\section{Recovering the surface in the rank scheme}\label{rank}

We now pass from the field calculations to schemes over the integers. Every choice of a monomial list in a fixed degree defines a list over $\ZZ$. Subspaces which vary in our argument are Grassmannian variables, and all bases of such subbundles can be taken on the standard affine charts. Thus a coefficient of an equation can vary over the local base even when the motivating linear algebra was first written in a residue field.

Adjoin $n$ new variables spanning $Z$ and set $T=S[Z]$, $W=V\oplus Z$, $N=m+n$, $b=\dim T_2-\dim U$. Take $n$ a sufficiently large power of four. For a general
\[
                              F\in (R[Z]_5)^*
\]
the conclusions of Theorems~\ref{detectthm} and~\ref{apolarthm} hold simultaneously since these are nonempty opens of the same affine space. One can take the point over a purely transcendental extension of the residue field using independent parameters. This preserves the original singularity type by smooth projection from a relative affine space at the generic point of the indicated fiber.

Concretely we take $F$ on the total space of the dual of the bundle of degree-five quotients with the old ideal imposed. This bundle exists by Section~\ref{surface}, using the decomposition by degree in the new variables. Its fiber is exactly the affine space in the display. The point obtained by adjoining general coefficients therefore has the given type before the comparison with the rank scheme.

Use the scheme defined by the rank bound $b$ for the pairing $T_2\times T_3\to k$ given by the variable quintic $F'$, with a rank-$b$ pivot inverted. The kernel $U''$ on the side of quadrics is then a subbundle deforming $U$. Equivalently we can keep $U''$ and impose $F'(U''T_3)=0$, since the pivot recovers the kernel over any test ring.

Choose old monomial pivots for $U''$ and write a basis as $u_j'+v_j$, with $u_j'$ old and $v_j$ in $V Z\oplus\operatorname{Sym}^2Z$. Slice by the shears of old variables by new variables. Their differentials give exactly the independent derivative directions in the $v_j$ by rigidity. Choose the same number of individual $v$ entries detecting these directions by an invertible minor and set them to zero. The group times this slice maps étale to the rank locus near the point. Indeed the incidence requiring an inverse translate of a variable point to lie in the slice is group times slice, and projection is étale by the invertible relative Jacobian in the group coordinates. This works over singular bases.

A shear takes $v\in V$ to $v+\sum c_i(v)z_i$ and fixes $Z$. It acts on functionals by inverse substitution. At our point its infinitesimal effect on the kernel replaces $u$ by
\[
                      u+\epsilon\sum_i z_i\partial_{c_i}u .
\]
The old block is unchanged. Proposition~\ref{rig} makes this map injective on the $mn$ shear parameters. We choose $mn$ scalar positions in the mixed coefficients giving an invertible minor. This supplies exactly the hypotheses of Lemma~\ref{slice}. In particular the slice is imposed in the incidence including the quintic. It does not require fixing any coefficients of that quintic.

Select a list of old linear products with the $u_j'$ specializing to a basis of $H$, and old monomial pivot rows for this list. For every remaining old product subtract the combination cancelling its pivot rows. This gives a residual $h_\nu$ in a fixed complement of $H$ in $S_3$, and the product combinations $k_\nu'$ used to form the residuals specialize to a basis of $K$. Using the same combinations with $u_j'+v_j$ and multiplying by each new quadratic $q$ gives
\[
                    F'((h_\nu+k_\nu'(v))q)=0 .
\]
Treat $h_\nu$ and $v$ as unknown columns in these linear equations. Their coefficients are regular in $F'$ and the old chart entries. At the given point the detection theorem and the slice say the matrix is injective, since the fixed complement identifies with $R_3$. A unit maximal minor kills \textbf{all} the unknowns exactly in the local ring. In particular the old products have precisely the rank of $H$, recovering the incidence of Section~\ref{surface}.

To see the linearity explicitly let $M$ be the matrix of the old products, with columns ordered as chosen and remaining, and rows ordered as pivot and complementary. Put
\[
             M=\begin{pmatrix}P&Q\\ B&D_0\end{pmatrix},
             \qquad
             E=\binom{-P^{-1}Q}{1}.
\]
The columns of $E$ are the combinations denoted by $k_\nu'$, and the lower block of $ME$ is $D_0-BP^{-1}Q$. With the mixed and new coefficients included, let $\Delta M$ be the additional rows of products, extending the old rows by zero. Then $\Delta M E$ is linear in the mixed and new coefficients, with $E$ depending only on the old chart. The arbitrary unknown residual columns in the lower old block have values in a free module identified at the point with $R_3$. Applying $F'(-q)$ to both sets of rows gives precisely the detection matrix, evaluated at the variable chart. A left inverse exists after localizing at the chosen minor. The fact that the residual columns are themselves functions of $M$ does not affect the conclusion that these functions vanish.

Conversely the vanishing of that lower old block is exactly the old rank condition by the pivot calculation. The missing subspace $H'$ is recovered as the span of the chosen columns. Once the mixed and new coefficients vanish the entire quadratic kernel is old, and the incidence on $F'$ is exactly the condition that it annihilate the degree-five old ideal extended to $T$. We have therefore proved the following stronger local description.
\begin{prop}\label{rankprop}
Near the chosen point the shear slice of the rank scheme is isomorphic to an open of the vector bundle of dual degree-five quotients over the incidence of Section~\ref{surface}. On the rank scheme the cokernel
\[
                      T_4/(U'')^2
\]
of the products of its universal quadratic kernel is locally free near that point.
\end{prop}
\begin{proof}
The two constructions above are inverse morphisms since the pivots give regular formulas in either direction. On the slice the indicated quotient is the direct sum of $S_4/(U')^2$ and all positive new-degree summands of $T_4$. The former is locally free by Section~\ref{square}. An invertible substitution of variables induces an isomorphism of the corresponding quotients, so this description proves local freeness after pullback to the product of the group and slice. Its map to the rank scheme is \'etale at the chosen point. Faithfully flat descent for finite locally presented modules over the local rings gives the assertion there and hence in a neighborhood.
\end{proof}

This proves Theorem~\ref{cat} in affine space. Our functional is nonzero. Removing the origin and passing to the projective rank locus is locally projection with fiber $\mathbb G_m$, proving the projective statement as well.

\section{From the homogeneous point to all tables}\label{tables}

Fix the point of Section~\ref{rank}. We take the image on the Hilbert scheme by forming its apolar quotient. To avoid any issue of residue-field enlargement in passing to this image, we will compare pointed charts with functionals included. Choosing a trace is smooth, and all rank conditions used to choose the chart hold at the image by extension of scalars.

\subsection{Tangent vectors}

Let $J$ be the apolar ideal of $F$, $A=T/J$ and $\ell=2(1+N+b)$. Theorem~\ref{apolarthm} gives the Hilbert function $(1,N,b,b,N,1)$, and in particular a perfect pairing in complementary degrees with trace $F$. The negative-weight tangent space of $\operatorname{Hilb}^{\ell}(\mathbb A^N)$ at this point consists precisely of translations. Indeed an ideal map $\delta:J\to A$ of degree $-i$ for $i>0$ gives the functional $F\delta$ on $(J/J^2)_{5+i}=(T/J^2)_{5+i}$. This is injective on maps, since multiplication tests every component of $\delta$ by perfect pairing. By the degree-six and higher-degree calculations in Section~\ref{apolar} all these functionals are zero for $i>1$ and for $i=1$ they are exactly the independent derivatives coming from translations. The identification of ideal maps with tangents follows by taking corrections of the relations modulo the ideal in a first-order flat quotient.

We spell out both identifications. Write $k$ for the field and $k_\epsilon=k[\epsilon]/(\epsilon^2)$. A flat quotient on a first-order deformation has kernel generated as a submodule by pairs of the form $f+\epsilon g$, $f\in J$, with $g\bmod J$ determined by $f$. This follows from lifting $f$ to the kernel by flatness, and from the identity that the annihilator of $\epsilon$ in a free quotient is its image under multiplication by $\epsilon$. Closure of the kernel under polynomial multiplication gives $T$-linearity of $f\mapsto g\bmod J$. Conversely, given such a linear map, take all pairs with the specified residue of $g$. They form an ideal, and a lift of a vector-space basis of $A$ is a free basis of the quotient. This gives the tangent space $\Hom_T(J,A)$ and is compatible with degree shifts.

For an ideal map $\delta$ of degree $-i$, the ideal $J$ kills the target, so $\delta$ kills $J^2$. For a homogeneous $f\in J_j$, if $0\le j-i\le5$, test $\delta(f)$ against $T_{5+i-j}$ using the perfect pairing. These values are exactly $F\delta(tf)$ in degree $5+i$. Outside that range $\delta(f)$ vanishes automatically. Hence the functional on that single degree is an injective test. For $i=1$ the map induced by translating the variables by $\epsilon c$ gives $F(\partial_c f)$ there. Section~\ref{apolar} therefore achieves the full possible dimension. The argument does not silently discard deformations whose first nonzero contribution comes from relations of degree six.

\subsection{A chart with integral weights}

Choose a monomial basis chart respecting the degrees, using all monomials of degrees zero and one and complementary monomials thereafter. Products on this free basis satisfy commutativity, associativity, the unit equations and the equations evaluating each basis monomial to its named vector in the generators. These tables represent the chart since they give exactly the free quotients with the indicated basis. Give each entry weight equal to output degree minus total input degree. The equations are homogeneous for these weights, including constants of weight zero, and infinitesimal changes of fixed weight correspond to the same degree shift on ideal maps.

Slice by setting $N$ entries of weight $-1$ to zero whose differentials detect translations. As above, translation times slice is étale at the point, working where the translated quotient stays in the chart. On the slice there are no tangents of negative weight. All negative-weight equations are in the ideal of negative entries, and their coefficient matrix on those entries has full column rank at the point. Otherwise a variation of the negative entries alone would satisfy all equations, since nonnegative-weight equations have zero differential on these directions there. A unit minor therefore forces all negative entries to vanish over the local ring. The slice near the point is exactly the chart of filtered tables where output degree can only stay the same or increase. This proves a scheme statement over the integers, without deleting any nilpotents.

More explicitly, for basis vectors $e_i$ represented by monomials $m_i$ of degree $d_i$, write $e_i e_j=\sum_h a_{ij}^h e_h$. The weight is $d_h-d_i-d_j$. In the coefficient of $e_h$ in a product of three vectors, the intermediate degree cancels, leaving $d_h-d_i-d_j-d_k$ in either association. In evaluating a monomial the same cancellation leaves $d_h-\deg m_i$ in the coefficient of $e_h$. A constant required on the right hand side has weight zero. At the homogeneous table all nonzero-weight entries are zero. This proves the required grading directly in coordinates, including for the equations that ensure generation.

The sign of the negative weight corresponds to the degree of the output relative to the monomial being corrected. For a variation supported on a fixed weight, expanding an arbitrary product to first order inserts just one corrected multiplication. The total degree shift is that weight, so the variation gives an ideal map of that degree. Conversely, correcting a homogeneous relation expressing each product in the fixed monomial basis reads off each tangent entry from the ideal map. Translation acts by changing the images of the variables and reexpressing the basis monomials in the changed frame. Its formulas are regular where the determinant of that frame is a unit.

Applying Lemma~\ref{slice} before Lemma~\ref{neg} is essential. A negative entry could otherwise vary along a free translation direction. After taking the slice, every negative entry vanishes in the local ring. Conversely a filtered table automatically satisfies the selected slice equations. The two subschemes thus agree near the point since there are only finitely many entries.

\begin{cor}\label{elementary}
Every irreducible component through the constructed point has a nonempty open over which the geometric finite schemes are supported at one point. In particular the constructed scheme is not smoothable over its residue field, even after extension to an algebraic closure.
\end{cor}
\begin{proof}
On the filtered chart the span of the positive-degree monomials is an ideal with sixth power zero and quotient the base. A geometric fiber is therefore supported at zero. Translation preserves the number of support points, and the \'etale map from the translation product is open near the point. This gives an open neighborhood in the full scheme with the asserted support property. The same comparison persists over a geometric fiber. The length is greater than one, so the open neighborhood is disjoint from the locus of distinct reduced points and also misses its closure.
\end{proof}

This conclusion concerns the particular points constructed here. It does not supply a criterion for smoothability of an arbitrary local Gorenstein algebra.

\section{Lower terms of the inverse system}\label{lower}

The role of lower terms in classifying short local rings by inverse systems is studied in \cite{er3,er4}. For example, over an algebraically closed field of characteristic zero an extremal Gorenstein local ring of socle degree at most four is canonically graded \cite[Theorem 3.1]{er4}, and the same paper gives a counterexample in degree five. The desired statement here concerns the actual space of lower coefficients over a varying top form. There is no need to remove them by automorphisms, even at a geometric point.

We finish the local comparison by a calculation in a truncated polynomial ring. The appropriate trace here is any linear functional giving a perfect multiplication pairing. It need not be the ordinary trace of the regular representation, which can be degenerate even in characteristic zero for an algebra with nilpotents.

Adjoin to the filtered chart a linear functional on the quotient for which the multiplication pairing is perfect, an open condition in a vector bundle containing the given trace. All products of degree at least six vanish. Pullback gives forms $F_0,\ldots,F_5$ in the duals of the corresponding polynomial degrees. Conversely on $T_{\le5}$ form the matrix of the pairing
\[
                (p_i,q_j)\longmapsto F_{i+j}(p_i q_j),
                \qquad F_r=0\quad(r>5).
\]
Its kernel is an ideal in the truncated polynomial ring by associativity. The rank-$\ell$ condition with the monomial basis pivot inverted gives a free quotient on that basis and recovers the functional, since evaluation of the pairing at one gives its value. We detail why the recovered quotient is filtered and exactly what the rank requires.

To make the truncation precise write $B$ for a local test ring and $Q=T_B/(W)^6$, where $(W)$ denotes the positive-degree ideal. The filtered table gives a surjection from $Q$, since all products of six generators have degree at least six in the filtration and that filtration piece is zero. A trace $\tau$ on the quotient pulls back to $\Phi\in Q^*$. The ideal of the quotient is exactly
\[
              \{p\in Q:\Phi(pq)=0\text{ for all }q\in Q\}.
\]
The inclusion from left to right follows from the factorization, and the reverse inclusion uses perfectness on the quotient and surjectivity from $Q$. Conversely the radical of any such pair matrix is stable under multiplication by $Q$ because $\Phi((ap)q)=\Phi(p(aq))$. The rank pivot makes the quotient free and its descended pairing perfect. These constructions are inverse over every local test ring on the pivot chart.

\subsection{Necessity of the fourth-degree condition}

Use the basis in degrees zero through two as the low list, and the basis in degrees three through five as the high list. Both have length $\ell/2$. The high-high block is zero and the low-high block is invertible near our point, with invertible complementary-degree blocks for $F_5$ by the triangular degree pattern. In a rank-$\ell$ quotient the high list spans its own orthogonal complement. All monomials of degree at least three thus lie in its span. Pairing successively with degrees two, one and zero, or using the triangular blocks, shows that degree five uses only degree five and degree four uses only degrees four and five. Explicitly a degree-five monomial pairs to zero with degrees one and two, first forcing its degree-three coefficients to vanish by pairing with degree two, then its degree-four coefficients by pairing with degree one. The degree-four case uses just degree two.

The pairings between *all* quadrics and cubics have rank exactly $b$, since all cubics use the high list and only its $b$ degree-three entries can contribute. With $U''$ the kernel for $F_5$ on quadrics, the remaining quadratic directions $U''$ are orthogonal to all high entries, so they too use only the high list. In particular
\[
                                F_4((U'')^2)=0 .
\tag{9.1}
\]
This also proves that the table is filtered, since all monomials of each degree expand only in that degree or higher.

One way to check the assertion on the orthogonal complement is to write the pairing in the chosen quotient basis as
\[
                 \begin{pmatrix}D&P\\P^{\mathsf t}&0\end{pmatrix}.
\]
In the order low then high, an element orthogonal to the high list has zero low coordinates since $P^{\mathsf t}$ is invertible. The blocks of $P$ against degrees five, four and three in that order are upper triangular in the low degrees zero, one and two. Their diagonal sizes are $1,N,b$. Reduction at the homogeneous point gives invertibility of each. Therefore the successive eliminations just made are valid over $B$.

For a degree-two monomial, subtract the appropriate linear combination of the chosen degree-two entries to obtain an element of $U''$. This uses that those entries pair invertibly against the chosen degree-three entries. Its remaining expansion lies in the high list. Together with the calculations for degrees three to five, this proves the filtration assertion for an arbitrary monomial of positive degree. Products of the chosen basis monomials are included in that statement.

\subsection{Sufficiency and the smooth comparison}

Conversely suppose $F_5$ satisfies the rank condition of Section~\ref{rank} and (9.1) holds. Take the enlarged high list consisting of \textbf{all} degree-three through degree-five monomials and a basis of $U''$. Their mutual block is zero, by the rank kernel and (9.1). Together with the low list they span the truncated ring. Since the low list pairs invertibly with the original high list, every additional high vector can be made orthogonal to the entire ring by subtracting its uniquely determined combination of the original high list matching its low pairings. This gives precisely the required rank over any local test ring.

In this direction the enlarged list need only span with the low entries. It need not be a basis before taking the radical. Its mutual pairings vanish for three separate reasons. Two monomials of degree at least three have product zero in $Q$. A quadric in $U''$ paired against a cubic gives zero by the definition of the quintic kernel, and higher degrees give zero by truncation. Two elements of $U''$ pair by $F_4$ on their product, precisely the additional condition. The chosen low and high entries already give a perfect block of size $\ell$ on the open where their complementary pairings are invertible. The subtractions described above put every further column in the radical. Thus the rank assertion holds by the split pivot criterion, including the vanishing of all larger minors.

In bundle notation the filtered chart with trace is locally open in the total space of
\[
         \left(\bigoplus_{i=0}^3 T_i^*\right)
                  \oplus \left(T_4/(U'')^2\right)^*
\]
over the rank scheme. Here all the $T_i$ denote the constant bundles. Proposition~\ref{rankprop} ensures that the last dual really represents all the solutions over every test ring. Taking the dual of a nonflat cokernel without that step could have changed the functor under base change.

\begin{proof}[Proof of Theorem~\ref{main}]
Start with the surface point of the prescribed type. Its incidence chart is locally the embedded Hilbert chart by Section~\ref{surface}. Adjoining the quintic is smooth on the open of Section~\ref{rank}, and the shear comparison identifies the type there with the type on the rank scheme. Adjoin the lower terms just calculated, taking them zero at the point. This is again smooth. Forgetting the perfect trace projects an open of a vector bundle onto the filtered chart and is smooth at the given point. Finally the translation slice comparison of Section~\ref{tables} gives the full Hilbert scheme type. These steps are smooth pointed maps in either direction, and hence compose as equivalences of types.

The Hilbert function and the assertion on translations follow from Section~\ref{apolar}. With the old embedding fixed, every sufficiently large power of four for the number of new variables works. The deficit $\binom{N+1}{2}-b$ is the fixed dimension $u$ of the old space of quadratic equations.
\end{proof}

\subsection{Relative dimensions as a check}

Let $r_i=\dim R_i$, with $r_0=1$, and write $c_4=\dim T_4/(U'')^2$ at the point. Define
\[
 \begin{aligned}
 f_5&=\sum_{i=0}^5 r_i\binom{n+4-i}{5-i},\\
 f_{<5}&=c_4+\sum_{i=0}^3\binom{N+i-1}{i}.
 \end{aligned}
\]
The first expression is the rank of the quintic bundle and the second the rank of the lower terms. In the following calculation use relative tangent spaces over the residue characteristic, transporting them to the common field of the constructed data. If $t$ is the tangent dimension of the embedded surface Hilbert scheme, the catalecticant rank scheme has tangent dimension
\[
                     t+f_5+mn.
\]
Indeed the chart on the slice has relative dimension $f_5$ and the group has dimension $mn$. The full Hilbert scheme of points has tangent dimension
\[
             t+f_5+mn+f_{<5}-\ell+N .
\]
Adjoining the trace contributed $\ell$ and translating contributed $N$. Both formulas follow from the tangent exact sequence of a smooth map and invariance under \'etale maps. These counts are consequences of the local comparisons. Their equality alone would give no information on the nilpotents in the equations.

\section{Thickness and components}\label{thick}

There are consequences more precise than the existence of nonreduced points. We give the details because the same examples apply to the matrix and tensor schemes below.

\subsection{A smooth invariant of the generic local ring}

Let $\mathcal N$ be the nilradical of a locally Noetherian scheme. The ranks of the successive modules
\[
            \mathcal N^i/\mathcal N^{i+1}
\]
as modules over the reduction make sense wherever those modules are locally free. We include $i=0$, with $\mathcal N^0=\OO$. A finite sequence $h_0,\ldots,h_{a-1}$ of positive integers with $h_0=1$ will be called the specified ranks when these are their ranks for $0\le i<a$ and $\mathcal N^a=0$ in a neighborhood of the point.

\begin{lemma}
The existence of a neighborhood with specified ranks is invariant under smooth pointed equivalence. So is the condition that $p^a=0$ and $p^{a-1}\ne0$ in the local ring for a specified prime $p$ and integer $a\ge1$.
\end{lemma}
\begin{proof}
For a smooth morphism $Y\to X$ one has $\mathcal N_Y=\mathcal N_X\OO_Y$. Locally the right hand side is nilpotent, and the quotient is smooth over the reduced base so is reduced. Flatness identifies the successive quotients by pullback. At the specified points the induced map on reduced local rings is faithfully flat. Thus finite locally free modules of the specified ranks ascend and descend, and vanishing of a power of the ideal does also. Finiteness of the modules permits shrinking to a neighborhood. For the condition on $p$ simply use faithful flatness of the local homomorphism. The support of the ideal $(p^{a-1})$ is closed and could be smaller than a neighborhood. To get the neighborhood assertion for $p$ one must assume it on one side and use openness of the smooth map for descent, as we do below.
\end{proof}

\begin{theorem}\label{profile}
Let $B$ be a finite-dimensional local $\mathbb Q$-algebra with residue field $\mathbb Q$, maximal ideal $\mathfrak n$ and Hilbert function
\[
              h_i=\dim_{\mathbb Q}\mathfrak n^i/\mathfrak n^{i+1}.
\]
There are irreducible components of Hilbert schemes of points over $\mathbb Q$ whose generic local rings have exactly these successive dimensions over their own residue fields. The geometric general point of each such component represents a local Gorenstein algebra of socle degree five. The same assertion about the successive dimensions holds for the quintic rank loci. Both conclusions persist after extension to $\mathbb C$.
\end{theorem}
\begin{proof}
Choose a basis of $B$ consisting of $1$ and lifts of bases of the successive maximal ideal quotients. Invert a common multiple $D$ of the denominators of the multiplication constants. The free span over $\ZZ[1/D]$ is closed under multiplication, and the multiplication identities hold by inclusion into $B$. The basis vectors other than $1$ generate a nilpotent ideal with quotient $\ZZ[1/D]$. After possibly increasing $D$, the powers of the ideal are the spans of the indicated final segments of the basis, since these equalities hold over $\mathbb Q$ and involve only finitely many finitely generated modules.

Take the point over the generic point of $\Spec\ZZ$ and apply the two main theorems and the lemma. On the generic fiber we obtain a nonempty open with the specified ranks. Every irreducible component meeting it has its generic point there. At a generic point of a Noetherian scheme the local ring is Artinian local with nilradical equal to its maximal ideal. This proves the assertion on dimensions.

For the point schemes intersect the open with the one provided by Corollary~\ref{elementary} and the filtered trace charts. On a geometric filtered fiber the span of the basis entries of degree at least $i$ is exactly the $i$th power of the positive ideal. One inclusion follows by filtration, the other by the fact that the entries are monomials. Its Hilbert function is the specified symmetric function and the trace makes it Gorenstein. Translations preserve these properties. The open image contains the constructed point, giving the asserted generic statement. Finally reduced finite type schemes over $\mathbb Q$ are geometrically reduced. Thus the nilradical and the ranks pull back under extension to $\mathbb C$, and the nonempty opens remain nonempty.
\end{proof}

Here $B$ is an input controlling the local ring of the parameter scheme. It need not be Gorenstein. It should be distinguished from the finite Gorenstein algebra classified by the parameter point. For instance take
\[
              B=\mathbb Q[s,t]/(s^2,st,t^3).
\]
The powers of the maximal ideal have successive dimensions $1,2,1$. The generic local ring consequently has length four and nilpotence order three. Taking instead $\mathbb Q[t]/(t^4)$ preserves that length but gives nilpotence order four. This distinguishes two phenomena that would both be recorded simply as a component of multiplicity four by a length calculation.

\subsection{Vertical components}

For every prime $p$ and $a\ge1$, apply the same argument to $\Spec\ZZ/(p^a)$. The property that $p^a=0$ and $p^{a-1}\ne0$ at every point of an open neighborhood is preserved in both directions. For the forward direction use faithful flatness at every point upstairs. For descent take the open image of the neighborhood and apply faithful flatness to a chosen point above each point of the image. Thus there are components supported over $p$ on which the generic local ring has characteristic precisely $p^a$. The successive nilradical ranks are all one through index $a-1$ by the lemma. In particular the generic length is exactly $a$.

The existence of a lift through the last permitted order is a different issue. The local characteristic alone gives no such lift. The smooth maps in the equivalence permit us to prove its existence.

\begin{cor}\label{lift}
For every prime $p$ and $a\ge1$ there is a finite field $k$ of characteristic $p$ and a standard graded local Gorenstein $k$-algebra $A$ of socle degree five with the following property. For an Artin local ring $D$ with residue field identified with $k$, a finite flat lift of $A$ to $D$ exists if and only if $p^aD=0$. In particular a lift exists to a local ring of characteristic exactly $p^a$.
\end{cor}
\begin{proof}
Take the finite zigzag of smooth pointed maps connecting the point of $\Spec\ZZ/(p^a)$ to the constructed Hilbert point. We can work with finite type neighborhoods throughout. Indeed in a finite zigzag each smooth map is locally of finite presentation. In descending from a finite type neighborhood by a smooth map one may restrict to the open image and use descent of local finite type under a smooth cover. Shrinking to affine neighborhoods and their inverse images gives finite type charts containing the given points.

We explain carefully how to keep a graded point while moving to a finite field. In the Hilbert chart of Section~\ref{tables}, restrict the final point to the locally closed locus on which all entries of nonzero weight vanish and the complementary-degree pairing with the degree-five coordinate is perfect. Here the chosen degree-five basis consists of one vector, so taking its coefficient defines that trace. These conditions hold at the original point. Also require the point to be in the open where $p^a=0$ on the full chart. The vanishing of the other entries is used only for choosing the new residue point. No such equations are imposed in lifting it.

Form the finite type scheme of tuples of points of the zigzag with common field of definition, matching under every arrow, with these restrictions on the last member. Equivalently take the product over $\ZZ$ and impose the graph conditions, using affine neighborhoods of the chosen points with arrows defined between them. Such neighborhoods can be chosen starting at the targets and pulling back, since the oriented path has no directed cycles. The scheme is nonempty. Indeed the given residue fields admit compatible embeddings in a common algebraically closed field, successively extending an embedding along a field extension when necessary. We can enlarge the field at every step. These embeddings define one geometric point of the matching scheme. It lies over $p$, so the scheme has a closed point with finite residue field $k$ over $\mathbb F_p$.

Regard all members of the resulting tuple as $k$-valued points. If $p^aD=0$ there is a lift of the first member to $D$. Go along the zigzag. In the direction of an arrow compose the lifted point with the map. In the reverse direction use smoothness to lift the prescribed $k$-point over the given $D$-point, successively through the powers of the maximal ideal. These are local Artin tests, so the infinitesimal lifting property needs no further open cover. The final $D$-point is a finite flat lift. The graded condition and the perfect pairing on the special fiber give the required $A$.

Conversely an abstract finite flat lift gives an embedded lift by lifting generators and using Nakayama. Its map to the Hilbert scheme factors through the chosen open on which $p^a$ vanishes. Thus $p^aD=0$. Finally choose a monic lift over $\ZZ/(p^a)$ of a monic irreducible polynomial presenting $k$ over $\mathbb F_p$. Its quotient is finite free of positive rank over $\ZZ/(p^a)$, is local by reduction modulo the nilpotent ideal $(p)$, and has the indicated characteristic.
\end{proof}

Compare \cite[Corollary 5.3]{path}, which already gives prescribed lifting height for finite schemes. The extra conditions here concern the graded Gorenstein structure and the socle degree of the special fiber. The lift in Corollary~\ref{lift} is not required to be graded.

\subsection{Allowing larger lengths and dimensions}

For a fixed type, after the first realization of length $\ell$ in dimension $N$, it occurs on the Gorenstein open for every $L\ge\ell$ and every $M\ge N$, if the requirement of single support is dropped when $L>\ell$. Indeed projection to the first $N$ coordinates identifies the open where these coordinates generate the quotient with a bundle of $M-N$ additional elements of the universal algebra. Conversely evaluating the additional variables at those elements gives the graph family. Being generators is open since a finite list of words suffices locally.

For the length, add $L-\ell$ distinct reduced points disjoint from the original support. Their coordinates may be chosen as independent variables over the residue field, a smooth extension in the pointed sense. The disjoint-union morphism from the open product of the Hilbert schemes for the chosen lengths is \'etale there. To see this, over a nilpotent extension the labelled decomposition of the finite quotient lifts uniquely by lifting the corresponding orthogonal idempotents. For a square-zero ideal and a lift $e$ of an idempotent, $2e-1$ is a unit since its square is $1+4(e^2-e)$. Subtract $(e^2-e)/(2e-1)$ to get the unique idempotent lift. Products and sums give orthogonality and completeness by uniqueness. The summands are finite locally free and their supports stay disjoint. This proves the infinitesimal criterion and the morphism is locally of finite presentation. Length-one Hilbert schemes are affine spaces, so the type is unchanged. The disjoint union is Gorenstein since this condition is local at the support.

Over an algebraically closed field of characteristic zero this also gives a consequence in the stable range of \cite[Theorem 1.2]{bk}. For each input $B$ of Theorem~\ref{profile}, all sufficiently large $L,M$, and every $d,i$ satisfying
\[
                    L\le i\le d-L ,
\]
the exact-rank-$L$ scheme of the $(i,d-i)$ catalecticant in $M+1$ variables has components with the prescribed generic dimensions. Indeed embed the affine chart into projective space, an open condition on finite subschemes by properness of the universal family. The smooth surjection from the open projective bundle of that theorem pulls the specified ranks back to the rank scheme. This application has different quantifiers from the fixed quintic theorem. It works uniformly for large ranks and numbers of variables at the expense of increasing the degree.

\section{Cyclic modules and algebra laws}\label{matrix}

Let $\mathcal A_r$ denote the scheme of multiplication tensors and unit vectors satisfying the polynomial identities for a commutative associative unital algebra on a fixed free module of rank $r$. Denote by $\mathcal A_r^{\rm tr}$ the scheme with a specified linear functional for which the matrix of pairings of basis vectors is invertible. Forgetting that functional is an open part of a vector bundle projection. Its image is open, and on geometric fibers includes exactly the finite Gorenstein algebras. To see the last assertion, split a finite algebra over an algebraically closed field into its local factors. In a local factor any nonzero ideal meets the socle, by taking a last nonzero product with powers of the maximal ideal. Thus a linear form nonzero on a one-dimensional socle yields a perfect multiplication pairing. Conversely a socle of dimension greater than one has a nonzero line killed by any given linear form and that line belongs to the radical of the pairing.

\begin{prop}
Every type of finite type over $\ZZ$ occurs on $\mathcal A_r$ and on $\mathcal A_r^{\rm tr}$ for some $r$, at a local algebra of socle degree five. It also occurs with a fixed unit equal to the first basis vector.
\end{prop}
\begin{proof}
Adjoin a frame of the quotient bundle on $\Hilb^r(\AAf^N)$. The resulting scheme is isomorphic to the open of $\mathcal A_r$ with $N$ marked elements generating the algebra. The isomorphism transfers multiplication to the frame and remembers the images of the variables. In reverse, evaluate polynomials at the marked elements and take the kernel. The two projections, forgetting the frame or forgetting the generators, are smooth. Use Theorem~\ref{main} and adjoin a perfect trace if desired. A unit vector is nonzero in every residue algebra of positive rank. On the chart where a chosen coordinate is invertible it can be used as a column of an invertible matrix with the other columns taken from the standard basis. Changing to this basis expresses the varying-unit chart as a product with the open of allowed vectors.
\end{proof}

For commuting $N$-tuples of $r$ by $r$ matrices use the full scheme $\mathcal C_{N,r}$ cut out by entries of pairwise commutators. Adjoining a vector $v$ with the property that the words in the matrices applied to $v$ span is an open in a vector bundle. Evaluation at that vector is a surjection from $T$ onto the framed module. Its kernel is an ideal precisely because the action is a module action of $T$. In reverse the matrices are multiplication by the coordinates and $v$ is the class of $1$. This is the usual cyclic correspondence \cite{hj,js}. In particular, as in \cite[Remark 3.8]{js}, the two smooth projections transport singularity statements between the cyclic open and the Hilbert scheme.

In the present construction all matrices at the chosen point are nilpotent, and every product of six is zero. Their generated unital algebra is the local Gorenstein algebra itself, by faithfulness of its regular representation. Thus the full commutation equations realize all types at such tuples. Nilpotence is a property of the chosen tuple. We impose no nilpotence equations on the surrounding scheme. Li \cite{li} treats generic nonreducedness for triples of complex matrices, whereas the number of operators here grows. A different universality phenomenon for selected pairs of commuting operators is studied in \cite{graph}. Here every pair commutes.

The same comparison applies to the Quot scheme of length $r$ quotients of a free module of any positive rank $s$ on $\AAf^N$. On the open where the first generator is cyclic, the quotient is the cyclic algebra with $s-1$ arbitrary elements marked. This is a vector bundle over the Hilbert scheme. In particular the prescribed generic nilradical ranks can already be achieved on components meeting this open for each $s$. Surjectivity of the first generator is open by the same spanning determinant used above.

\section{The commutation and 111 equations}\label{tensor}

We conclude with two equation schemes where the comparisons can be made directly over rings. For the 111 equations of Buczy\'nska and Buczy\'nski \cite{bb} we use the map written in \cite[Equation (1.1)]{jlp}. We give a separate elimination on a pivot open because pointwise equivalence of tensor conditions would not be enough for an application to Murphy's law.

\begin{theorem}\label{tensors}
Allow the common dimension $r$ of three tensor slots to vary. Every singularity type of finite type over $\ZZ$ occurs on the scheme of normalized commutation equations and on the scheme of 111 equations. One can impose the open conditions of a specified invertible slice in each slot. The corresponding statements hold on symmetric trilinear forms with a specified invertible slice. Over $\ZZ[1/2]$ every type over that base also occurs on the scheme of symmetric trilinear forms whose slice matrices commute for a fixed standard scalar product.
\end{theorem}

The normalized equations in the nonsymmetric case mean pairwise commutation after identifying the second input with the output by a prescribed invertible slice. Changing the frame in the first input simply replaces the list of endomorphisms by invertible linear combinations. Clearing powers of the chosen determinant gives the same ideal on the open where it is a unit.

\subsection{Two invertible slices}

Let $T:A\times B\to C$ be bilinear on three free modules of equal rank $r$. Fix first basis vectors $a,b$ in the two inputs and require the slices $P=T(-,b)$ and $Q=T(a,-)$ invertible. Identify both inputs with $C$ by these maps. Then
\[
                   x*y=T(P^{-1}x,Q^{-1}y),\qquad e=T(a,b)
\]
is a bilinear law with two-sided identity $e$. Conversely a law with identity and two frames $P,Q$ carrying $a,b$ to $e$ recover $T$. The frames are smooth choices, locally open in the free choices of their remaining columns. The unit extends locally to a basis since in every nonzero residue algebra the unit is nonzero.

The normalized commutation equations say the left multiplications commute. Applying them at the unit first gives commutativity of the law, after which
\[
                    (x*y)*z=z*(x*y)=x*(z*y)=x*(y*z).
\]
The converse is immediate. This is an identity of functors over commutative rings.

For the 111 test take the map on triples of endomorphisms $(D,E,H)$ given by the two differences among
\[
                  (Dx)*y,\qquad x*(Ey),\qquad H(x*y).
\]
Require rank at most $3r^2-r$ by minors. This is the common-intersection test in the three slots, with changes of frames and transpose in the output slot understood. In the kernel, evaluation at $x=e$ and $y=e$ forces
\[
                    D=E=H,\qquad H=L_d=R_d,\qquad d=H(e)
\]
where $L,R$ denote left and right multiplication. In particular on the direct summand $H(e)=0$ the map is split injective locally, since these evaluations recover the triple there. This gives an invertible pivot of size $3r^2-r$. The minors therefore say exactly that the remaining $r$ columns can all be eliminated, so every $d$ has a kernel lift. Equivalently every element commutes and multiplication by every element satisfies the displayed three-way identity, precisely commutativity and associativity. These are scheme comparisons, since the pivot argument works over arbitrary local test rings.

Here are the elimination details for the 111 equations. Put
\[
 \begin{aligned}
 R_1(x,y)&=(Dx)*y-H(x*y),\\
 R_2(x,y)&=x*(Ey)-H(x*y).
 \end{aligned}
\]
Taking these two differences instead of consecutive differences is an invertible row operation. The map $(D,E,H)\mapsto H(e)$ is a split surjection locally, so its kernel has rank $3r^2-r$. On that kernel the values $R_1(e,e),R_2(e,e)$ recover $De,Ee$. The values $R_1(e,y)$ then recover $H(y)$, after which $R_1(x,e),R_2(e,y)$ recover $D,E$. This gives a linear left inverse for the restricted map. Hence there is a pivot locally, and the complementary columns vanish after elimination exactly when the kernel maps onto the full module of possible $H(e)$.

If $d=H(e)$ has such a lift, evaluating at the unit gives $D=E=H$ and $H(y)=d*y=y*d$. Lifting every basis vector therefore gives commutativity, and the equation $R_1=0$ becomes $(d*x)*y=d*(x*y)$ for each basis vector $d$. This is associativity. Conversely a commutative associative law gives the entire kernel by multiplication. This proves equality of the two equation schemes on the indicated open. The two fixed input slices also guarantee conciseness. Each input is detected by evaluating against the other fixed input, and the output is spanned by products. Thus using triples of endomorphisms gives the usual map of the three slot images with their full ranks.

Apply Section~\ref{matrix} and the frame choices above. For the third invertible slice, choose coordinates in the output so that its prescribed first covector is a perfect multiplication trace. A nonzero linear functional on a vector space can always be made the first coordinate in a frame. Nondegeneracy of this slice is open, so imposing it at the constructed point preserves the type.

\subsection{Symmetry}

For a symmetric trilinear form $T$ on a free module fix a first basis vector $e$ and require $\beta=T(e,-,-)$ invertible. Define $x*y$ by
\[
                     \beta(x*y,z)=T(x,y,z).
\]
The law has identity $e$, is commutative, and $\beta$ is invariant. The preceding equations again impose precisely associativity, by identifying the output dual with the module by $\beta$. The form $\beta$ equals $\tau(x*y)$ on a pair $x,y$, with $\tau=\beta(e,-)$. Conversely a commutative associative law with this unit and a perfect multiplication trace gives the trilinear form $\tau(x*y*z)$. Thus the schemes are isomorphic, also in characteristic two for symmetric trilinear coefficients.

For a direct check of the symmetry comparison, invariance of $\beta$ follows by permuting the three entries of $T$. The identity $e*x=x$ follows by pairing both sides with every $z$. Conversely, associativity gives a well-defined trilinear form by taking the trace of a product of three elements, and its slice at the identity gives back the prescribed perfect trace pairing. These are mutually inverse formulas on the determinant open. We use symmetric multilinear coefficients throughout, without identifying them with cubic polynomials by polarization in small characteristic. The fixed-unit assertion in Section~\ref{matrix} supplies the required points.

\subsection{Fixed scalar product}

Over $\mathbb Z[1/2]$ an orthonormal frame for a perfect symmetric form is a smooth choice available after étale extension. Indeed diagonalize locally and adjoin square roots of the diagonal units. The derivative of the Gram matrix map at the identity for the standard form is $D\mapsto D+D^{\mathsf t}$, onto symmetric matrices when two is a unit. Thus adjoining this frame identifies the data with a symmetric tensor in orthonormal coordinates and a change of basis. In these coordinates the quadrics are the commutators of the symmetric slice matrices, equivalently associativity for a commutative law with invariant scalar product. The unit need not be fixed. The unital locus is open here, since invertibility of multiplication by some vector $x$ gives the unit $L_x^{-1}x$ by associativity and cancellation, and conversely the unit itself has invertible multiplication. One may allow $x$ to vary and project smoothly. The trace is recovered by pairing with the unit. This proves the fixed-form claim.

To see the scheme comparison in the last case, start with an algebra law with trace and adjoin an isometry from the standard form to its multiplication pairing. Transporting the law gives a symmetric tensor in standard coordinates and remembers the invertible matrix of transport. Conversely a symmetric tensor with commuting slices in standard coordinates specifies a commutative multiplication using the scalar product to raise the third index. Commuting left multiplications imply associativity even without a specified unit, by the displayed three-factor identity. On the unital open the formula for the identity from an invertible multiplication is regular and independent of the chosen vector by uniqueness. Taking the trace with that identity and transporting by an arbitrary invertible matrix recovers the framed data. The projections by frame choice are smooth after inverting two. This proves Theorem~\ref{tensors}.

These last quadrics appear in work on orthogonally decomposable tensors \cite{bds}. We use the full zero scheme of the quadrics, and make no claim that the points belong to the closure of the orthogonally decomposable locus. Likewise, the rank tests on triples of endomorphisms do not identify our points with minimal border rank tensors. Passing from a system of necessary equations to a reduced variety could lose both the points and their nilpotent structure.

\begin{cor}
For each $B$ as in Theorem~\ref{profile}, there are components on the tensor schemes of Theorem~\ref{tensors} in characteristic zero with generic nilradical ranks given by the Hilbert function of $B$. The components can be taken to meet the indicated invertible-slice opens for the first three assertions and the unital open for the last assertion.
\end{cor}
\begin{proof}
The comparison uses only open restrictions, isomorphisms and smooth pointed maps. Apply the nilradical calculation of Section~\ref{thick} and pass to the generic point of a component meeting the resulting neighborhood.
\end{proof}

\section{Scope and further questions}

The affirmative answer to Erman's question uses the full Hilbert scheme twice. First, on the projective surface side there must be enough embedded deformations to represent the prescribed singularity. Second, on the finite algebra side every deformation must pass through the filtered comparison after translations. Keeping a particular old subspace, a grading or a trace fixed at this second stage could change the type. The shear calculation removes the first choice, the negative tangent calculation handles the second, and the open bundle of traces handles the third.

There are several ways one might try to strengthen the result. The finite geometry in Section~\ref{detection} uses the number of old cubic monomials and of linear syzygies to supply separate tests. To obtain a dimension bound independent of the input one would have to replace even the high-dimensional complete embedding used to present the surface. The dimension-sixteen result up to retraction in \cite{path} gives a natural comparison, but the present arguments give no fixed dimension.

Socle degree five is also a genuine parameter of the proof. The filtered trace calculation has two equally long lists, in degrees zero through two and three through five. The higher list is totally isotropic for degree reasons. In socle degree four there is a middle pairing of degree two with itself. It is then impossible to repeat the argument simply by shifting the high list down one degree. Also the first rank test would have to use the same degree on both sides. It remains worthwhile to ask whether every type can occur in the full Hilbert scheme at a graded Gorenstein point of socle degree four.

Finally, Corollary~\ref{elementary} places these examples away from the smoothable component. In the setting of secant varieties, the distinction between arbitrary Gorenstein schemes and smoothable ones is important \cite{ver}. The construction leaves open how much of the statement can be recovered under a smoothability constraint. Even for the present nonsmoothable examples it would be interesting to minimize the number of independent quadrics required to realize a given singularity type.

\end{document}